\documentclass[a4paper,10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hcentering,footskip=24pt,textwidth=444pt,textheight=665pt,top=84pt,headheight=8pt,headsep=16pt]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\dd}{\,d}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\cR}{\mathcal R}
\newcommand{\cG}{\mathcal G}
\newcommand{\cT}{\mathcal T}
\newcommand{\Ah}{\widehat A}
\newcommand{\Pd}{\Pi_{\rm d}}
\newcommand{\trp}{^{\mathsf T}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\seq}{\ell^2(\N_0)}
\title[BV Bounds for Systems with Physical Viscosity]{%
  Wave Structure and Uniform BV Bounds\\
  for Hyperbolic Systems with Physical Viscosity}

\begin{document}
\begin{abstract}
This manuscript establishes global bounds on the total variation of solutions to
strictly hyperbolic systems with a state-dependent viscosity matrix.
The bounds are uniform in time and in the viscosity parameter $\nu$.
The hypotheses include a common symmetrizer and genuine coupling. The viscosity
matrix may be singular, with fixed range for divergence-form
diffusion and constant rank for nondivergence-form diffusion.
The proof decomposes
the spatial derivative into sequences of moments of the wave speeds.
An estimate for the antisymmetric tensor of two such sequences
controls interactions within a characteristic family.
The viscous estimates require initial data prepared at scale $\nu$.
Every sufficiently small BV datum admits such approximations, and
the solutions converge as $\nu\downarrow0$ independently of the
approximation. The limit is characterized by a condition on its jumps
and the equation for its diffuse derivative. For conservation laws
with divergence-form diffusion the limit is the entropy solution.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{intro}

Consider the system
\begin{equation}\label{introeq}
 u_t+A(u)u_x=\nu\,\partial_x\big(B(u)u_x\big),
 \qquad t>0,\quad x\in\R,
\end{equation}
where $\nu>0$ and $u=u^\nu$ has initial data $u_0^\nu$.
The matrices $A$ and $B$ are smooth in a neighborhood of a constant
state $u_*\in\R^n$. Assume that $A$ is strictly hyperbolic
and that there exists a smooth, symmetric positive definite
matrix $S(u)$ such that
\[
        SA=A\trp S,\qquad SB=B\trp S\ge0 .
\]
The range of $B$ is a fixed subspace, possibly proper, and no
eigenvector of $A$ belongs to $\ker B$. The latter is the
genuine coupling condition of Shizuta and Kawashima \cite{SK}.

Symmetry and genuine coupling are standard hypotheses in the
theory of hyperbolic--parabolic systems. In a broad class of
physical systems the symmetrizer comes from the thermodynamic
entropy. For a conservation law with $A=Df$, the Hessian
$S=D^2\eta_e>0$ of a convex entropy symmetrizes $A$ \cite{FL}.
The condition on $SB$ is equivalent to symmetry and nonnegativity
of $BS^{-1}$, the matrix of the viscous flux in entropy variables
\cite[Definition~2.1]{KS}. Genuine coupling is a separate condition.

A fundamental example is the full $3\times3$ Navier--Stokes--Fourier
system for a compressible gas in one space dimension,
\[
 \partial_t\begin{pmatrix}\rho\\ \rho v\\ \rho E\end{pmatrix}
 +\partial_x\begin{pmatrix}\rho v\\ \rho v^2+p\\ v(\rho E+p)\end{pmatrix}
 =\nu\,\partial_x\begin{pmatrix}0\\ \mu v_x\\ \mu v v_x+\kappa T_x\end{pmatrix}.
\]
Here $\rho$, $v$ and $T$ denote density, velocity and temperature.
For an ideal gas, $p=R\rho T$ and $E=c_vT+v^2/2$. For $\rho,T>0$,
the Hessian of the negative physical entropy density symmetrizes
the system. If $\mu,\kappa>0$, then $\ran B=\{0\}\times\R^2$ and
$\ker B$ consists of density variations at fixed $v,T$. These
change the pressure, whereas a contact preserves it. Both acoustic
modes change $v$. Thus genuine coupling holds (Section~\ref{hypotheses}).

The idea of selecting weak solutions of the Cauchy problem by
vanishing viscosity goes back at least to Lax's 1952 report
\cite[pp.~9--11]{Lax52}. The results below establish the vanishing
viscosity limit for the full gas system above with initial
data regularized at scale $\nu$. For every sufficiently
small BV datum $u_0$ near $u_*$, the Navier--Stokes--Fourier
solutions with mollified data $\varphi_\nu*u_0$ converge as
$\nu\downarrow0$ to the entropy solution of the full Euler
equations with initial datum $u_0$.

When $B=I$, Bianchini and Bressan \cite[Theorem~1]{BB} proved
uniform BV bounds, $L^1$ stability and convergence for strictly
hyperbolic systems with small BV data. For the barotropic
Navier--Stokes equations, Chen, Kang and Vasseur
\cite[Theorem~2.1]{CKV} proved convergence to the small BV solution
of the Euler equations for adapted initial data. Adapting the strategy of \cite{BB}, Haspot and Jana
\cite[Theorem~2.1]{HJ} proved BV bounds with nonsingular viscosity for
matrices commuting with $A$.

Bressan \cite[Open Problem~2]{BressanSurvey} asked whether uniform
BV bounds and convergence extend to nonlinear, positive semidefinite
diffusion as in \eqref{introeq}. Here the viscosity matrix may couple distinct
characteristic families and leave some components undiffused.
The analysis also covers the equation with right hand side $\nu B(u)u_{xx}$.
In this case the range of $B$ may vary at constant rank.
For this class of systems the main theorem gives global smooth existence
and the uniform estimate
\[
             \sup_{\nu>0}\sup_{t\ge0}\TV(u^\nu(t,\cdot))\le C\delta
\]
for initial data prepared at scale $\nu$ and sufficiently small
size $\delta$.
The initial data are smooth, with all derivatives of positive order bounded
and integrable. Besides smallness of the variation and of the distance
from $u_*$, the quantitative bounds in \eqref{prep} involve only
the first five derivatives of $y\mapsto u_0^\nu(\nu y)$.
The stability estimate involves one
derivative of the initial difference, whose contribution is at
most $C\nu\delta$.

Every $u_0$ of sufficiently small total variation near $u_*$
admits prepared approximations by convolution at scale $\nu$.
For each fixed regularization and every family of prepared
approximations, the following implication holds as $\nu\downarrow0$.
\[
  u_0^\nu\longrightarrow u_0\quad\text{in }L^1_{\rm loc}(\R)
  \quad\Longrightarrow\quad
  u^\nu\longrightarrow u
        \quad\text{in }C([0,T];L^1_{\rm loc}(\R))
\]
for every finite $T$. The limit $u(t)=S_tu_0$ is independent
of the approximation. In particular, the domain of the limiting
semigroup contains a full neighborhood of $u_*$ in the norm
$\|u_0-u_*\|_\infty+\TV(u_0)$.

\medskip
\noindent\emph{Decomposition into viscous waves.}
The proof of the variation estimate in \cite{BB} relies on a
decomposition of $u_x$ along the directions of viscous traveling
waves. Bianchini and Bressan first developed this use of center
manifolds for a class of $2\times2$ systems in \cite{BBtrace}.
For \eqref{introeq} a profile $U((x-\sigma t)/\nu)$ satisfies
\[
                (B(U)U')'=(A(U)-\sigma I)U' .
\]
When $B$ is singular, part of this equation is an algebraic
constraint on the slope. The compression of $A$ to $\ker B$
can have an eigenvalue equal to $\sigma$ even when $\sigma$
is a simple characteristic speed of the full system. This occurs
at the contact speed of a heat-conducting gas. For the singular
ordinary differential equations governing viscous profiles in
Eulerian coordinates, see Bianchini and Spinolo \cite{BS}.

The decomposition of $q=u_x$ uses two variables. The complex
parameter $z$ separates speeds, while the spatial frequency $\xi$
determines which equation to solve. At low frequencies the
resolvent of the frozen profile operator is regular on small
circles about the characteristic speeds. At the remaining
frequencies genuine coupling gives decay in time. Combining the
two equations gives a function $V(z)$ whose contour integrals
recover $q$ exactly.

For a wave traveling with speed $\sigma$ near $\lambda_i$, the
corresponding function is $q/(z-\sigma)$. Its successive moments
on the circle of radius $\eta$ about $\lambda_i$ are
\[
 (q,aq,a^2q,\ldots),\qquad
 a=(\sigma-\lambda_i)/\eta,\qquad |a|<1 .
\]
On this sequence $P_i=\lambda_i I+\eta L$, with $L$ the backward
shift on $\ell^2$, acts by multiplication by $\sigma$.
The initial condition used for general data changes these moments
on a traveling wave by an exponentially decaying term
(Section~\ref{lift}).

The main estimate concerns waves of the same family. If $w_i$
denotes the sequence of scalar amplitudes, the estimate reads
\[
 \int_0^\infty\!\!\int_\R
   |w_i\otimes P_iw_i-P_iw_i\otimes w_i|\dd x\dd t
       \le C\delta^2 .
\]
The integrand vanishes on an eigenvector of $P_i$. For a sum
of two eigenvectors the tensor contains the difference of their
speeds as a factor. The estimate follows by restricting a tensor
in two spatial variables to the diagonal. This is the counterpart
of the area estimate of Bianchini and Bressan
\cite[\S8, (8.9)--(8.11)]{BB}. The same antisymmetric tensor
appears in the source terms of the equations for the amplitudes
and in the estimates for the linearized system.

\medskip
\noindent\emph{Identification of the limit.}
When $A$ is not the Jacobian of a flux, the values of $u$ on the
two sides of a discontinuity do not by themselves define the
product $A(u)u_x$. In the theory of Dal Maso, LeFloch and Murat
\cite{DLM} one prescribes a family of paths in state space.
Here the viscous equation determines a condition on the traces
and speed at almost every jump. The traces must be joined by a
sequence of smooth paths satisfying the uniform smallness bound
in \eqref{admissible}, with residual in the profile equation
tending to zero in $L^1$. This condition and the equation for the diffuse
part of the derivative characterize the limiting trajectory.
The dependence of the limit on $B$, anticipated in
\cite[Remark~15.4]{BB}, occurs even for two positive viscosity
matrices commuting with $A$ (Section~\ref{differentlimits}).

For $A=Df$ and diffusion in divergence form, the
jumps of the limit satisfy the shock inequalities of Liu \cite{Liu}.
Hence the limit is the small BV entropy solution of
$u_t+f(u)_x=0$ (Section~\ref{entropyproof}). In particular the
limit is independent of the choice of $B$ within this class.

Section~\ref{results} gives the precise statements.
Section~\ref{outline} reduces the viscous estimates to $\nu=1$
and outlines the proof. Sections~\ref{diss}--\ref{stability}
establish these estimates. Sections~\ref{scaling}--\ref{entropyproof}
prove convergence and characterize the limit.

\clearpage
\section{Main results}\label{results}

\subsection{Equations and hypotheses}\label{hypotheses}
For $\nu>0$ and $\theta\in\{0,1\}$ consider the Cauchy problem
on $\R$ for $u=u^\nu$,
\begin{equation}\label{pde}
 \begin{split}
 u_t+A(u)u_x
  &=\nu\big(B(u)u_{xx}+\theta\,DB(u)[u_x]u_x\big),\\
 u(0,x)&=u_0^\nu(x).
 \end{split}
\end{equation}
For $\theta=1$ the diffusion is $\nu\,\partial_x(B(u)u_x)$.
For $\theta=0$ it is $\nu B(u)u_{xx}$. The state $u$ takes values
near a constant $u_*\in\R^n$.
Assume the following hypotheses on a fixed neighborhood of $u_*$.
\begin{enumerate}
\item[(H1)] The matrices $A,B$ are smooth. There is a smooth symmetric
positive definite $S$ such that $SA$ is symmetric and $SB$ is symmetric
and nonnegative.
\item[(H2)] $A_*=A(u_*)$ has simple eigenvalues, and no eigenvector
of $A_*$ belongs to $\ker B_*$, where $B_*=B(u_*)$.
\item[(H3)] For $\theta=0$, $B$ has constant rank. For $\theta=1$,
$\ran B$ is a fixed subspace.
\end{enumerate}

\smallskip
\noindent\emph{Entropy and genuine coupling.}
Condition (H1) is the standard symmetric structure of
Kawashima and Shizuta \cite[\S2, Definition~2.1]{KS}.
For a conservation law with $A=Df$, let $(\eta_e,Q_e)$ be an
entropy pair with $D^2\eta_e>0$. Differentiating
$DQ_e=D\eta_e\,Df$ and using symmetry of the second derivatives
gives
\[
 S=D^2\eta_e,\qquad SA=A\trp S .
\]
For this choice of $S$, the remaining requirement in (H1) is
that $BS^{-1}$ be symmetric and nonnegative. This is the matrix
of the viscous flux in entropy variables $v=D\eta_e(u)\trp$,
since $Bu_x=BS^{-1}v_x$. The entropy identity for the inviscid
flux alone imposes no such condition on $B$.

The exclusion of characteristic vectors from $\ker B_*$ in (H2)
is the Shizuta--Kawashima genuine coupling condition \cite{SK}.
Strict hyperbolicity and (H3) are additional assumptions.
The characteristic fields are arbitrary, without assumptions
of genuine nonlinearity or linear degeneracy. The matrix $A$
need not be the Jacobian of a flux.

\smallskip
\noindent\emph{Example.}
Consider a heat-conducting ideal gas with positive density and
temperature. In the variables $(\rho,\rho v,\rho E)$, with $E=c_v T+v^2/2$ and
$p=R\rho T$, the Hessian of $-\rho(c_v\log T-R\log\rho)$
symmetrizes the flux. The viscous flux
$(0,\mu v_x,\mu v v_x+\kappa T_x)\trp$ gives
$SB=(\mu/T)\,dv\otimes dv+(\kappa/T^2)\,dT\otimes dT$.
For positive coefficients the kernel consists of density changes
at fixed $v,T$. These change the pressure and hence cannot be
contact directions. Acoustic directions change the velocity.
In fact $k=(1,v,E)\trp$ spans the kernel and
$Ak=vk+RT(0,1,v)\trp$. The last term belongs to the range,
the fixed plane of zero density increment. Thus the compression
of $A$ to the kernel in the $S$ inner product has speed $v$,
precisely the contact speed.
If $\kappa=0$, the same entropy still gives (H1), but the
contact direction belongs to the kernel and (H2) fails.

\subsection{Preparation at the viscosity scale}\label{datascale}
Write $\|\cdot\|_p$ for the spatial $L^p$ norm. For $k\ge0$
an integer and $g\in H^k_{\rm loc}(\R)$, set
\[
 \|g\|_{H^k(j,j+1)}
   =\left(\sum_{\ell=0}^k\int_j^{j+1}
                   |\partial_x^\ell g(x)|^2\dd x\right)^{1/2},
 \qquad
 \|g\|_{X^k}=\sum_{j\in\mathbb Z}\|g\|_{H^k(j,j+1)} .
\]
The derivatives are weak derivatives on the whole line.
The term $\ell=0$ includes $g$ itself. Take the square root
on each interval before summing over $j$. For vector or Hilbert
space valued functions, $|\cdot|$ denotes the corresponding norm.

For $\nu>0$ define
\begin{equation}\label{scalednorm}
 \|g\|_{X_\nu^k}=\nu\|g(\nu\,\cdot)\|_{X^k},\qquad X=X^0 .
\end{equation}
Thus $X_1^k=X^k$. The factor $\nu$ gives this norm the same
scaling as $L^1$. By Cauchy--Schwarz and the embedding of
$W^{1,1}(0,1)$ into $L^\infty(0,1)$, respectively,
\begin{equation}\label{cellbounds}
 \|g\|_1\le\|g\|_{X_\nu^k}
 \le C_k\sum_{\ell=0}^{k+1}\nu^\ell\|\partial_x^\ell g\|_1 .
\end{equation}
Indeed, for the upper bound apply the embedding to each derivative
of $g(\nu\,\cdot)$ of order at most $k$ on each unit interval.

Fix $C_0>0$. A smooth datum $a$ is \emph{prepared at scale $\nu$
and size $\delta$} if all its derivatives of positive order are
bounded and integrable and
\begin{equation}\label{prep}
 \|a-u_*\|_\infty\le\delta,\qquad
 \TV(a)\le\delta,\qquad \|a'\|_{X_\nu^4}\le C_0\delta .
\end{equation}
The last norm is precisely $\|\partial_y[a(\nu y)]\|_{X^4}$
and involves the first five derivatives of $a$.
The two end states may differ.

\subsection{Uniform estimates for the viscous problem}
\begin{theorem}\label{main}
Assume \textup{(H1)--(H3)}. There exist $\delta_0,C>0$ depending
only on $C_0$ and the system near $u_*$.
For every $\nu>0$ and every datum $a$ prepared at scale $\nu$ and
size $0<\delta\le\delta_0$, \eqref{pde} with $u_0^\nu=a$ has a unique
global smooth solution $u^\nu(t)=S_t^\nu a$ with
$u_x^\nu\in C([0,T];X_\nu^4)$ for every finite $T$. Moreover,
\begin{equation}\label{tv}
 \sup_{t\ge0}\TV(S_t^\nu a)\le C\delta .
\end{equation}
For two such data $a,b$ with integrable difference,
\begin{equation}\label{preparedflow}
 \sup_{t\ge0}\|S_t^\nu a-S_t^\nu b\|_1
 \le C\|a-b\|_{X_\nu^1}.
\end{equation}
\end{theorem}

For $g=a-b$, subtracting the mean on each interval of length
$\nu$ and applying the Poincar\'e inequality gives
\begin{equation}\label{cellcomparison}
 \|g\|_{X_\nu^1}\le\|g\|_1+C\nu\|g'\|_{X_\nu^0}
                    \le\|g\|_1+C\nu\delta .
\end{equation}
In particular the contribution of the derivative in the stability
estimate tends to zero with $\nu$.

\subsection{Approximation of BV initial data}\label{approxdata}
For $\rho>0$ let
\[
 \cD_\rho=\{a:\R\to\R^n\,\mid\,
                 \|a-u_*\|_\infty+\TV(a)\le\rho\}.
\]
Every $u_0\in\cD_\delta$ admits approximations satisfying
\eqref{prep} at size $\delta$ with a common constant $C_0$.
Indeed, fix a nonnegative $\varphi\in C^\infty_c(\R)$ of integral
one and set
\[
 \varphi_\nu(x)=\nu^{-1}\varphi(x/\nu),\qquad
 u_0^\nu=\varphi_\nu*u_0 .
\]
Convolution preserves the first two bounds in \eqref{prep}.
Since $\partial_x^j u_0^\nu=\partial_x^{j-1}\varphi_\nu*Du_0$
for $j\ge1$, it follows that
\[
 \nu^{j-1}\|\partial_x^j u_0^\nu\|_1
 \le \|\varphi^{(j-1)}\|_1\,\TV(u_0).
\]
Taking $1\le j\le6$ in this estimate and using \eqref{cellbounds}
for $g=\partial_x u_0^\nu$ gives the last bound in \eqref{prep}.
The BV translation estimate yields
\begin{equation}\label{approxtrace}
 \|u_0^\nu-u_0\|_1
 \le \nu\,\TV(u_0)\int_{\R}|y|\varphi(y)\dd y .
\end{equation}
This holds even when $u_0$ has distinct limits at infinity.
In the limit statement below, take $C_0$ large enough for
this fixed mollifier.

\subsection{The vanishing viscosity limit}\label{limstatement}
Fix $(B,\theta)$ as in \textup{(H1)--(H3)}. For a bounded interval
$I=[a,b]$ and $\ell\ge0$ write $I^\ell=[a-\ell,b+\ell]$.

\begin{corollary}\label{limit}
There exist $r_0>0$, $C_*\ge1$ and $\Lambda>0$ such that
for $u_0\in\cD_{r_0}$ and $u_0^\nu\to u_0$ in $L^1_{\rm loc}$
with preparation \eqref{prep} at $\delta=r_0$,
\[
 S_t^\nu u_0^\nu\xrightarrow{\nu\downarrow0} S_tu_0
 \quad\text{in }C([0,T];L^1_{\rm loc}(\R))\quad(T<\infty),
\]
independently of the approximations. For $a,b\in\cD_{r_0}$ and $s,t\ge0$,
\begin{equation}\label{cone}
 \int_I|S_ta-S_tb|\dd x\le C_*\int_{I^{\Lambda t}}|a-b|\dd x,
 \qquad
 \|S_ta-S_sa\|_1\le C_*r_0|t-s|.
\end{equation}
The limit defines a semigroup on an invariant domain
$\cD_r\subset\cD\subset\cD_{r_0}$, $r=r_0/C_*$.
\end{corollary}

\subsection{Characterization of the limit}\label{characterization}
To specify the jump condition, write the profile equation in
the variable $y=(x-st)/\nu$. For a smooth path $U$ its residual
at speed $s$ is
\[
   \mathcal P_s(U)=(A(U)-sI)U'-B(U)U''
                          -\theta DB(U)[U']U'.
\]
Fix a sufficiently small threshold $d>0$. Choose the radius
$r_0$ in Corollary~\ref{limit} after $d$, with $r_0<d$.
A jump from $a$ to $b$ moving at speed $s$ is admissible if
there are smooth paths $U_j$ equal to $a$ on a left half-line and
to $b$ on a right half-line, with
\begin{equation}\label{admissible}
 \|U_j-u_*\|_\infty+\|U_j'\|_{X^4}\le d,\qquad
                  \|\mathcal P_s(U_j)\|_1\longrightarrow0 .
\end{equation}
The half-lines may depend on $j$. For example, let $\gamma$ be a
smooth path from $a$ to $b$ constant on both tails with
$(A(\gamma)-sI)\gamma'=0$. A short contact of this kind satisfies
the test by taking $U_j(y)=\gamma(y/j)$. The first-order term
vanishes and the $L^1$ norm of the viscous terms is $O(1/j)$.
The slope norm is at most $C\|\gamma'\|_1+o(1)$ by
\eqref{cellbounds} with $\nu=1$.

For $u_0\in\cD_{r_0}$ the following intrinsic characterization holds.
Among trajectories with trace $u_0$, Lipschitz in time in $L^1$
distance and taking values in $\cD_{C_*r_0}$, $u(t)=S_tu_0$ is
the unique one satisfying
\begin{equation}\label{diffuse}
               D_t^{\rm diff}u+A(\widetilde u)D_x^{\rm diff}u=0
\end{equation}
and \eqref{admissible} at $\mathcal H^1$-almost every jump.

Such trajectories are locally BV in space-time. In \eqref{diffuse}
the diffuse derivative includes both the absolutely continuous
and the Cantor parts, and $\widetilde u$ is the approximate limit.
At a jump, $a,b$ are the left and right traces and $(1,s)$ is
tangent to the jump curve. The limit can depend on $B$ even for
positive definite divergence viscosity.

\subsection{Conservation laws}\label{conslaws}
Suppose $A=Df$. Fix a left state $a$ and parameterize a local
Hugoniot curve by $b_i(z)$, starting at $b_i(0)=a$ in the $i$th
characteristic direction. Its speed $\sigma_i(z)$ satisfies
\[
       f(b_i(z))-f(a)=\sigma_i(z)(b_i(z)-a).
\]
Orient the parameter so that the right state is $b_i(z_b)$ with
$z_b>0$. Liu's condition requires that the speed of the full
jump be no larger than that of any intermediate jump from $a$,
\[
                s=\sigma_i(z_b)\le\sigma_i(z)\qquad(0\le z\le z_b),
\]
where the speed at zero is defined by continuity.

When the diffusion is in divergence form, including constant
$B$, the limit is the standard small BV solution of
$u_t+f(u)_x=0$ with Liu-admissible jumps. In particular it agrees
with the identity-viscosity limit independently of the admissible
matrix $B$. For every smooth convex entropy $\eta_e$ with entropy
flux $Q_e$, that is, $DQ_e=D\eta_e\,Df$, it satisfies
\[
                \partial_t\eta_e(u)+\partial_x Q_e(u)\le0
\]
in distributions.

Variable nondivergence diffusion may change even the speed of a
scalar shock. Thus the divergence hypothesis for entropy selection
concerns the viscous term as well as the first-order equation.

\subsection{Wave strengths and speeds}\label{decompresults}
A constant linear change of state coordinates makes $S(u_*)=I$.
Choose an orthonormal eigenbasis $r_i$ of $A_*$ and order the speeds.
Set
\begin{equation}\label{frozen}
 \lambda_1<\cdots<\lambda_n,\quad A_*r_i=\lambda_i r_i,\quad
 \beta_i=r_i\trp B_*r_i>0,\quad \pi_i=r_i r_i\trp .
\end{equation}
The strict inequality for $\beta_i$ follows from genuine coupling.
On a sufficiently small neighborhood of $u_*$ the
positive eigenvalues of $B$ stay uniformly away from zero.

Fix a radius $\eta>0$. On scalar and vector sequences indexed
by $k\ge0$ define the backward shift $L$ and the speed operators
\begin{equation}\label{shift}
 (Lv)_k=v_{k+1},\qquad F=\eta L,\qquad P_i=\lambda_i I+F .
\end{equation}
If $|\sigma-\lambda_i|<\eta$, the successive powers of
$(\sigma-\lambda_i)/\eta$ form an eigenvector of $P_i$ with
eigenvalue $\sigma$.

\begin{proposition}[Viscous wave decomposition and interaction estimates]\label{waveprop}
Let $u=u^\nu$ be a solution as in Theorem~\ref{main}.
Fix $\eta>0$ sufficiently small and take $\delta$ sufficiently small
depending on $\eta$. On $[0,T]\times\R$ the following conclusions
hold with constants independent of $T$ and $\nu$.

\smallskip
\noindent\textup{(i) Reconstruction.}
Set $q=u_x$ and $m=-u_t$. For each family there are square summable
sequences $W_i$ of state vectors and $w_i$ of scalars such that,
with $P=\bigoplus_i P_i$ and $JW=\sum_i W_{i0}$,
\begin{equation}\label{skgraph}
 \begin{gathered}
 q=JW,\qquad m=J(PW+f),\\
 f_i=(A-\nu\theta B_x-P_i)W_i-\nu B\partial_xW_i,\qquad
 W_i=R_i(F)w_i+Y_i,\\
 \partial_t w_i+P_i\partial_x w_i=s_i,\qquad
 \partial_x w_i=\nu^{-1}h_i(F)w_i+e_i .
 \end{gathered}
\end{equation}
Here $B_x=DB(u)[q]$. The column $R_i$ and scalar $h_i$ depend
on $(t,x)$ and are analytic in a speed offset on a disk larger than
$\eta$. Evaluation at $F$ means substitution in the power series.
With $d$ denoting the speed offset,
\[
 \|R_i(F)-r_i\|\le C\eta+C_\eta\delta,\qquad
 |h_i(0)|+|\partial_d h_i(0)+1/\beta_i|\le C_\eta\delta .
\]

\noindent\textup{(ii) Wave strengths and errors.}
With $|\cdot|$ denoting the sequence norm,
\begin{equation}\label{waveerrors}
 \begin{aligned}
 \sum_i\left(\sup_t\big(\|w_i(t)\|_1+\|Y_i(t)\|_1\big)
           +\iint (|s_i|+|e_i|)\right)&\le C\delta,\\
 \sum_i\iint (|f_i|+|Y_i|)&\le C\nu\delta .
 \end{aligned}
\end{equation}
\noindent\textup{(iii) Dissipation of speed dispersion.}
Approximating $P_iw_i$ by $\sigma w_i$ with
$\sigma=\lambda_i+\eta b$ gives the following estimate for the
least squared error. The quotient is set to zero at $w_i=0$.
\begin{equation}\label{scalediss}
 \frac{\eta^2}{\nu}\sum_i\iint
    \min_{|b|\le1/2}\frac{|(L-b)w_i|^2}{|w_i|}\le C\delta .
\end{equation}
\noindent\textup{(iv) Interactions.}
With $p\wedge r=p\otimes r-r\otimes p$ and the Hilbert tensor norm,
the interactions between distinct families and within each family satisfy
\[
 \sum_{i<j}\iint |w_i||w_j|
          +\sum_i\iint|w_i\wedge Fw_i|\le C\delta^2 .
\]
\end{proposition}

The second integrand in \textup{(iv)} vanishes whenever $P_iw_i$ is parallel to $w_i$.
This permits a wave to travel indefinitely at a single speed.

\section{Sketch of the proof}\label{outline}

\subsection{Reduction to unit viscosity}
For a solution of \eqref{pde} with initial datum $a$ set
\[
  \widetilde u(\tau,y)=u^\nu(\nu\tau,\nu y),\qquad
  \widetilde a(y)=a(\nu y).
\]
Then
\[
 \widetilde u_\tau+A(\widetilde u)\widetilde u_y
    =B(\widetilde u)\widetilde u_{yy}
       +\theta DB(\widetilde u)[\widetilde u_y]\widetilde u_y,
 \qquad \widetilde u(0)=\widetilde a .
\]
The dilation preserves the supremum norm and total variation,
and $\|\widetilde a'\|_{X^4}=\|a'\|_{X_\nu^4}$. It also gives
\[
 \|S_t^\nu a-S_t^\nu b\|_1
    =\nu\|S^1_{t/\nu}\widetilde a-S^1_{t/\nu}\widetilde b\|_1,\qquad
 \|a-b\|_{X_\nu^1}=\nu\|\widetilde a-\widetilde b\|_{X^1}.
\]
It therefore suffices to prove Theorem~\ref{main} for $\nu=1$.

The corresponding change of variables in \eqref{skgraph} is
\[
 \begin{aligned}
 (\widetilde W,\widetilde w,\widetilde Y,\widetilde f)(\tau,y)
    &=\nu(W,w,Y,f)(\nu\tau,\nu y),\\
 (\widetilde s,\widetilde e)(\tau,y)
    &=\nu^2(s,e)(\nu\tau,\nu y).
 \end{aligned}
\]
The coefficients $R_i,h_i$ are simply evaluated at
$(\nu\tau,\nu y)$. Since $\dd x\dd t=\nu^2\dd y\dd\tau$, the two
quadratic interaction integrals are invariant. The integrand in
\eqref{scalediss} is homogeneous of degree one in $w_i$, which
accounts for the factor $1/\nu$.

For the viscous estimates in Sections~\ref{outline}--\ref{stability} take
$\nu=1$, omit the tildes and write $(t,x)$ for the new variables.

\subsection{Relative speeds and traveling waves}
A viscous traveling wave can have small total variation and still
contribute an infinite amount to the space-time integral of the square
of its gradient. Indeed, for $u(t,x)=\bar u(x-\sigma t)$ one has
\[
  \TV(u(t))=\|\bar u'\|_1,\qquad
  \int_0^T\!\int_{\R}|u_x|^2\dd x\dd t=T\|\bar u'\|_2^2.
\]
An estimate uniform in $T$ must therefore distinguish an
interaction between waves from the translation of a single profile.

Consider a smooth matrix function $G$ along a line of speed $\sigma$. Write
$q=u_x$ and $m=-u_t$. Then
\begin{equation}\label{view}
 (\partial_t+\sigma\partial_x)G(u)=DG(u)[\sigma q-m].
\end{equation}
If, for the moment, $q=\sum_\alpha q_\alpha$ and
$m=\sum_\alpha \sigma_\alpha q_\alpha$, the right hand side is
$\sum_\alpha(\sigma-\sigma_\alpha)DG(u)[q_\alpha]$. In particular
it vanishes on an entire wave traveling at speed $\sigma$. This
observation suggests keeping track of the speed of each contribution
to $u_x$, even when several contributions from the same characteristic
family occur at one point.

Along a given smooth solution define two operators on columns $p$ by
\begin{equation}\label{HE}
 A^\circ=A-\theta B_x,\qquad Hp=A^\circ p-Bp_x,\qquad Ep=p_t+\partial_x(Hp).
\end{equation}
Here $B_x=DB(u)[q]$. The equations for the slope and the current are
\begin{equation}\label{qm}
                    Hq=m,\qquad Eq=0.
\end{equation}
Thus the equation gives the current $m$ in terms of the slope,
and equality of mixed derivatives gives the evolution of the slope.
For a profile of speed $\sigma$ they say
\[
                        Hq=\sigma q,\qquad Eq=0 .
\]

\subsection{From the resolvent to the speed moments}
For the matrix $A_*$ the residue of $(zI-A_*)^{-1}q$ at
$\lambda_i$ is $\pi_i q$. The profile identity
$Hq=\sigma q$ suggests the same calculation with $H$ in place
of $A_*$. On a traveling wave the resolvent equation has the
particular solution
\[
             (zI-H)V=q,\qquad V(z)=\frac{q}{z-\sigma}.
\]
The pole gives the speed and its residue gives the slope.
This calculation uses only the action of $H$ on $q$.

Take disjoint positively oriented circles
$\Gamma_i=\{|z-\lambda_i|=\eta\}$. If $\sigma$ lies inside
$\Gamma_i$, Cauchy's formula gives, for $k\ge0$,
\begin{equation}\label{geometric}
 W_{ik}=\frac{1}{2\pi\mathrm i}\int_{\Gamma_i}
       \left(\frac{z-\lambda_i}{\eta}\right)^k V(z)\dd z
       =\left(\frac{\sigma-\lambda_i}{\eta}\right)^k q .
\end{equation}
The other circles give zero. Multiplying $V$ by
$z=\lambda_i+(z-\lambda_i)$ replaces $W_{ik}$ by
$\lambda_i W_{ik}+\eta W_{i,k+1}$. This is the origin of the
backward shift in \eqref{shift}. Since $HV=zV-q$ and $EV=0$,
integration gives
\[
                  JW=q,\qquad HW=PW,\qquad EW=0 .
\]

Why retain the entire sequence? Put $a=(\sigma-\lambda_i)/\eta$.
Truncate \eqref{geometric} after $k=N$ and close the system by
setting $W_{i,N+1}=0$. The last component of the profile error
$(H-P_i)W_i$ is then $\eta a^{N+1}q$. Since $q$ translates at
speed $\sigma$,
\[
 \int_0^T\!\int_\R \big|((H-P_i)W_i)_N\big|\dd x\dd t
     =T\eta|a|^{N+1}\|q(0)\|_1 .
\]
For a nonconstant profile with $a\ne0$, every fixed truncation of
this form violates \eqref{waveerrors} for large $T$. The backward
shift allows $P_i$ to have every speed in the interval
$(\lambda_i-\eta,\lambda_i+\eta)$ as an eigenvalue. No fixed
finite matrix has this property.

The zeroth moment sums the residues inside a circle and loses
the locations of the poles. For instance, slopes $b$ and $-b$
with speeds $\sigma$ and $\tau$ inside the same circle cancel
in the zeroth moment. Their first moments add to
$(\sigma-\tau)b/\eta$.

The sum of two moment sequences still records the relative speed.
Indeed, let $p,r$ be sequences satisfying $P_i p=\sigma p$ and
$P_i r=\tau r$. Since $p\wedge r=p\otimes r-r\otimes p$,
their sum $w=p+r$ satisfies
\begin{equation}\label{two}
          w\wedge Fw=w\wedge P_iw=(\tau-\sigma)p\wedge r .
\end{equation}
The difference of speeds in \eqref{view} thus appears without
having to recover the two waves separately. The estimate for
$w_i\wedge Fw_i$ with the scalar amplitudes in \eqref{skgraph}
does not require $w_i$ to be a sum of eigenvectors.

\subsection{Why split the spatial frequencies?}
For general data the construction requires $W$ in $X^2$, hence in
$L^2_x(\ell^2)$, as in Proposition~\ref{moments}. In this space
even $JW=q$ and $HW=PW$ are in general incompatible. For the
heat equation $H=-\partial_x$ and $P=\eta L$, so at a fixed
time these identities would give
\[
 W_0=q,\qquad W_{k+1}=-\eta^{-1}\partial_x W_k,\qquad
 \widehat W_k(\xi)=(-\mathrm i\xi/\eta)^k\widehat q(\xi).
\]
For a Gaussian slope, frequencies $|\xi|>\eta$ make
$\sum_k\|W_k\|_2^2$ infinite. The resolvent equation also
encounters a singularity. Its Fourier multiplier
$(z+\mathrm i\xi)^{-1}$ is unbounded in $\xi$ at the two
points $z=\pm\mathrm i\eta$ of the circle.

For the heat equation there is a simple way to separate the two
roles of the resolvent. Choose a smooth cutoff $\chi$ equal to one
near zero and supported in $|\xi|<\eta/2$. Set
\[
 \widehat V(t,\xi,z)=
 \frac{\chi(\xi)\widehat q(t,\xi)}{z+\mathrm i\xi}
 +e^{-t\xi^2}\frac{(1-\chi(\xi))\widehat q(0,\xi)}{z}.
\]
Both terms solve the heat equation. The residues add to
$\widehat q(t,\xi)$, and for $k\ge1$ the moments are
$\chi(\xi)(-\mathrm i\xi/\eta)^k\widehat q(t,\xi)$.
The profile error $(H-z)V+q$ has transform
$-\mathrm i\xi(1-\chi(\xi))\widehat q(t,\xi)/z$.
It decays exponentially since its frequencies stay away from zero.

For a system write $H_*=A_*-B_*\partial_x$,
$E_*=\partial_t+\partial_x H_*$ and $\mathcal B=H-H_*$.
The two identities on a traveling wave become
\[
 (z-H_*)V=q+\mathcal B V,\qquad E_*V=-\partial_x(\mathcal B V).
\]
For general solutions the commutator $[E,H]V$ obstructs imposing
both equations on the whole line of frequencies. Near $\xi=0$ the
matrix $z-A_*+\mathrm i\xi B_*$ stays invertible on the circles.
Away from zero the homogeneous evolution decays exponentially.
Choose a smooth cutoff $\chi$ supported in the first region and
equal to one near zero, and let $\Psi=I-\chi$.
Apply $\chi$ to the first equation and $\Psi$ to the second,
using their respective left hand sides to define the two
summands of $V=Y+Z$. This gives
\begin{equation}\label{skcut}
 \begin{aligned}
 Y&=\chi(z-H_*)^{-1}(q+\mathcal B V),\\
 E_*Z&=-\Psi\partial_x(\mathcal B V),\qquad
 Z(0)=\Psi(z-A_*)^{-1}q(0).
 \end{aligned}
\end{equation}
Only the first line uses a spatial inverse. In the second line the
entire matrix evolves together. Even on a translating wave one
needs this second equation, since $\Psi q$ can translate without
decaying. The initial value in \eqref{skcut} supplies exactly
the part of the initial slope missing from the first line.

In particular, $Y$ and $Z$ need not equal $\chi V$ and $\Psi V$
where the cutoffs overlap. The quantities with prescribed frequency
support are the errors. Indeed
\[
 \begin{aligned}
 f(z)&=(H-z)V+q=(H_*-z)Z+\Psi(q+\mathcal B V),\\
 g(z)&=EV=E_*Y+\chi\partial_x(\mathcal B V).
 \end{aligned}
\]
Thus $f(z)$ vanishes near frequency zero and $g(z)$ has bounded
frequency support. The errors are related by
\begin{equation}\label{skdamp}
             Ef=(H-z)g+[E,H]V .
\end{equation}
The splitting in \eqref{skcut} allows one to solve for $g$ by the
same low frequency inverse and for $f$ by the same dissipative
evolution. Section~\ref{lift} derives these equations before taking
moments. Thus the cost of the two errors reduces to the initial
profile error and one commutator. Its cancellation is the reason
for keeping track of relative speeds.

\subsection{Recovering derivatives from variation}
Suppose provisionally that
\[
  \sup_{t\le T}\|q(t)\|_1\le K\delta.
\]
The estimates for the complementary frequencies and the subsequent
reduction to scalar amplitudes use spatial derivatives of the slope.
The same order of control in $X^4$ follows from this provisional
bound and the preparation of the initial datum.
In the energy of the slope, diffusion acts only on the range
of $B$. Section~\ref{energy} adds a cross term between the third
and fourth derivatives of $q$. Its transport contribution replaces
$B_*$ by its diagonal in the characteristic basis, up to a term
already controlled by diffusion. The diagonal is strictly positive
by \eqref{frozen}. This gives damping of all fourth derivatives.
Interpolation with the provisional variation bound controls the
lower orders.

\subsection{Selecting the amplitude}
The contour integrals give a sequence of state vectors $W_i$
for each family. To reduce it to one scalar sequence as in
\eqref{skgraph}, first select a component of $W_i$ whose spatial
derivative is available. At frozen coefficients
multiplication of the profile equation by $r_i\trp$ gives
\[
  \partial_x(r_i\trp B_* W_i)
                   =-r_i\trp F W_i-r_i\trp f_i .
\]
This singles out $r_i\trp B_* W_i/\beta_i$ as the scalar amplitude.
Section~\ref{graph} makes the same choice in a frame adapted
to the kernel and range of $B(u)$. Nonzero spatial growth rates
give a two-sided inverse in space for the other components.
If a speed of the kernel compression coincides with $\lambda_i$,
the construction uses an inverse in time.

Consider the frozen symmetric pair
\begin{equation}\label{resonexample}
 A_*=\begin{pmatrix}0&1&0\\1&0&0\\0&0&0\end{pmatrix},
 \qquad B_*=\diag(0,1,1).
\end{equation}
The full speeds are $-1,0,1$ and the undiffused speed is zero.
For a trial wave $v$ of speed zero with errors
$f=A_*v-B_*v_x$ and $g=v_t+(A_*v-B_*v_x)_x$, the first profile
row gives only $v_2=f_1$. The second profile row and the first
transport row give
\[
 v_1-\partial_x v_2=f_2,\qquad
 \partial_t v_1+\partial_x v_2=g_1 .
\]
Adding yields $\partial_t v_1+v_1=g_1+f_2$. This gives damping
even at coincident speeds. Section~\ref{graph} treats an entire
cluster in this way.

\subsection{The scalar equations and the interaction estimate}
In the representation $W_i=R_i(F)w_i+Y_i$ of \eqref{skgraph} the direction
$R_i$ depends on speed, so its action mixes the moments.
For example, if $R_i(d)=\sum_{k\ge0}R_{ik}d^k$, then
\[
           (R_i(F)w_i)_l=\sum_{k\ge0}R_{ik}\eta^k w_{i,l+k}.
\]
The spatial equation in \eqref{skgraph} describes the shape of the wave
and the time equation describes its motion. It remains to estimate the
remainder $Y_i$ and the two errors $e_i,s_i$.

To see the sign to expect in the spatial equation, freeze
the coefficients. A mode of speed $\lambda_i+d$ and spatial
growth rate $h$ satisfies
\[
       (A_*-\lambda_i-d)R=h B_*R,\qquad r_i\trp B_*R=\beta_i .
\]
Multiplication by $r_i\trp$ gives $\beta_i h=-d\,r_i\trp R$.
On the branch through $R(0)=r_i$ and $h(0)=0$ this gives
$h'(0)=-1/\beta_i$.
In the simplest case $h_i(F)=-F/\beta_i$ and $s_i=e_i=0$,
the two equations are exactly
\[
  w_{i,t}+\lambda_i w_{i,x}=\beta_i w_{i,xx},
       \qquad Fw_i=-\beta_i w_{i,x}.
\]
Diffusion decreases the integral of $|w_i|$ and dissipates the
part of $Fw_i$ perpendicular to $w_i$. This is precisely the
component that enters $w_i\wedge Fw_i$ in \eqref{two}. To estimate
the integral of the wedge itself, apply the dissipation estimate
at two spatial points (Section~\ref{diss}).

On $[0,T]\times\R$ define
\begin{equation}\label{interactiondef}
 \cA=\sum_{i<j}\iint |w_i||w_j|
             +\sum_i\iint |w_i\wedge Fw_i|,\qquad
 M=\sup_{t\le T}\sum_i\|w_i(t)\|_1 .
\end{equation}
Measures are usually suppressed in space-time integrals. The
time interval always starts at zero unless indicated otherwise.

Different families meet in a definite order. The mass of pairs
still approaching one another bounds the first sum in $\cA$.
Within a single family consider the tensor
\[
     Z=w_i(t,x)\otimes Fw_i(t,y)-Fw_i(t,x)\otimes w_i(t,y).
\]
Its value on $x=y$ is the wedge in the second sum.
Here the restriction $|b|\le1/2$ in the dissipation is decisive.
Set $L_1=L\otimes I$. For a skew tensor $V=Z(t,x,x)$ the
zeroth row contains at most half the squared norm, since the
zeroth column contains just as much and $V_{00}=0$. Thus
\[
 |L_1 V|\ge |V|/\sqrt2,\qquad
 \min_{|b|\le1/2}|(L_1-b)V|\ge(1/\sqrt2-1/2)|V|.
\]
The norm balance on the plane controls the integral of
$\min_{|b|\le1/2}|(L_1-b)Z|^2/|Z|$. To bound its trace,
differentiate in $y$. Since the second shift commutes with $L_1$,
the derivative is bounded by the same quantity times $C\eta$,
plus the sources. Integration from $y=x$ to infinity now controls
the wedge. Thus, writing
$D_\eta=\sum_i\iint(|s_i|+\eta|e_i|)$, this gives
\begin{equation}\label{skint}
     M\le\sum_i\|w_i(0)\|_1+D_\eta,\qquad
     \cA\le CM(M+D_\eta).
\end{equation}

\subsection{Cancellation in the sources}
Section~\ref{commsec} estimates the moments of the commutator in
\eqref{skdamp} before taking absolute values. For example, if $B$ is constant,
\[
 [E,H]W_i=-DA[m]W_i+DA[q]P_iW_i+DA[q]f_i .
\]
Use $q=JW$ and $m=J(PW+f)$. Up to errors, the contribution of family $j$ to the
first two terms is a bounded linear image of
\[
                 (P_j\otimes I-I\otimes P_i)(w_j\otimes w_i).
\]
For $i=j$ this is $-w_i\wedge Fw_i$. Thus the same tensor that
measures the difference of two speeds in \eqref{two} and is
controlled by dissipation in \eqref{skint} also bounds the
interaction within a family in the commutator.
For variable viscosity spatial derivatives also enter. Their
placement depends on which form of \eqref{pde} is used.
Including the cost of the initial errors gives
\begin{equation}\label{sksource}
   D_\eta+\sup_{t\le T}\sum_i\|Y_i(t)\|_1\le C(\delta+\cA).
\end{equation}

\subsection{The variation bound}
The construction gives $M\le CK\delta$ and initial mass at most
$C\delta$. Use \eqref{skint} and \eqref{sksource} to improve
the estimate on one of the two factors in the interaction bound.
This gives
\[
 M\le C(\delta+\cA),\qquad \cA\le CK\delta(\delta+\cA).
\]
For $K\delta$ small, absorb the term containing $\cA$.
Then $M$ and the remainders are bounded by $C\delta$ independently
of $K$. Since $q=JW$, this improves the provisional variation
bound for large fixed $K$. A second use of \eqref{skint} gives
$\cA\le C\delta^2$.

Section~\ref{close} carries this out on a smooth strip, using
the continuation result of Section~\ref{local}.

\subsection{The interaction of a wave with a perturbation}
Under translation of the solution, the infinitesimal perturbation is
$q$ and satisfies $Eq=0$. For a general perturbation $h$, the
equation for $Eh$ contains the difference
$DA[q]h-DA[h]q$. The viscosity contributes similar differences,
some under a spatial derivative. To avoid differentiating these
terms again in the profile equation, solve
\[
       (E+1)z=Eh,\qquad z(0)=0,\qquad k=h-z .
\]
Then $Ek=z$. Damping controls $z$, while $k$ admits a decomposition
with the same directions $R_i$ and spatial coefficients $h_i$ as
the slope.

Write $w,v$ for the amplitudes of $q,k$ in one family. The
alternating expression $DA[q]h-DA[h]q$ leads to the first of the tensors
\[
           w\otimes v-v\otimes w,\qquad
           w\otimes Fv-Fw\otimes v .
\]
The second comes from the speed difference in the commutator.
To estimate both, put $U=w(x)\otimes v(y)$, $U'=v(x)\otimes w(y)$
and $D_F=I\otimes F-F\otimes I$. The tensors $U-U'$ and
$D_F(U+U')$ are skew on $x=y$ and satisfy the same two spatial
equations. The diagonal estimate applies to each of them. Since
$2D_FU=D_F(U+U')+D_F(U-U')$, this controls both displayed products.
Each bound contains one factor of size $O(\delta)$ from the slope.
Absorption gives $\sup_t\|h(t)\|_1\le C\|h(0)\|_{X^1}$ in
Section~\ref{stability}.

Integration along the segment joining two initial data gives
\eqref{preparedflow}. The same estimate allows comparison of a solution
with a smooth curve by integrating the $X^1$ norm of its residual.

\subsection{Selection of the speed at a jump}\label{speedsketch}
Consider now the limit $\nu\downarrow0$ in Corollary~\ref{limit}.
At a jump of speed $s$, waves traveling faster and slower than $s$
could have mean speed $s$. To extract the approximate layers
in \eqref{admissible} one needs to exclude this cancellation.
Two norm balances for the moments
in Proposition~\ref{waveprop} determine both the mean speed and
the variance.

For one family set $\rho=|w_i|$ and
$c=\ip{w_i}{P_iw_i}/\rho^2$ where $\rho>0$, with $c=\lambda_i$
elsewhere. The norm balance
bounds the divergence of the current $\rho(1,c)$ uniformly in
the space of measures. The same balance applies to $(2I+L)w_i$
since $2I+L$ commutes with both amplitude equations in \eqref{skgraph}.
By \eqref{scalediss} and Cauchy--Schwarz, $P_iw_i-cw_i$ tends
to zero locally in $L^1$.
Hence $(2I+L)w_i$ differs from $(2+(c-\lambda_i)/\eta)w_i$ by a
term tending to zero in the same norm. The multiplier is positive,
so the second current is, up to a vanishing error,
\[
             \big(2+(c-\lambda_i)/\eta\big)\rho(1,c).
\]
Multiplying the second current by $\eta$ and adding
$(\lambda_i-2\eta)$ times the first gives $\rho c(1,c)$ up to
an error tending to zero locally in $L^1$.

Let $\mu_k$ be the weak limits of $\rho c^k\dd t\dd x$ along a
subsequence, $0\le k\le2$. Both $(\mu_0,\mu_1)$ and $(\mu_1,\mu_2)$
have measure divergence. Their restrictions to a smooth jump curve
are therefore tangent to it. On the curve this gives
\[
 \mu_1=s\mu_0,\qquad \mu_2=s\mu_1,\qquad
 \mu_2-2s\mu_1+s^2\mu_0=0 .
\]
The last identity says that the variance vanishes. Reconstruction
then controls $|u^\nu_t+s u^\nu_x|$ near almost every jump.
Section~\ref{jumpsection} uses this estimate to select a time slice
and construct the layers. Comparison with these layers determines
the motion of jumps, while comparison with the frozen linear flow
on intervals of small variation determines the evolution elsewhere
(Sections~\ref{scaling} and~\ref{limitproof}).

\section{Dissipation and the interaction of relative speeds}\label{diss}

The proof of \eqref{skint} uses only the two scalar equations
in \eqref{skgraph}. Throughout this section the norm of a
sequence is its real Hilbert norm. Use $M,\cA$ from
\eqref{interactiondef} and recall the cost of the sources,
\[
  D_\eta=\sum_i\iint(|s_i|+\eta|e_i|).
\]

\begin{proposition}\label{intprop}
Suppose $w_i\in C([0,T];L^1(\R;\seq))$ satisfy the scalar equations
in \eqref{skgraph} with integrable sources $s_i,e_i$. Assume $h_i$
are uniformly bounded and analytic on a fixed disk, real on the
real axis, and
\begin{equation}\label{hsmall}
 |h_i(0)|+|h_i'(0)+1/\beta_i|\le c_0\eta .
\end{equation}
For $c_0$ and $\eta>0$ sufficiently small one has
\begin{equation}\label{intbound}
 M\le\sum_i\|w_i(0)\|_1+D_\eta,\qquad
                   \cA\le C M(M+D_\eta).
\end{equation}
Here $C$ is independent of $T$ and $\eta$.
\end{proposition}

To understand the same-family term, suppose $Fw$ were parallel
to $w$ at a point. Then the speed there would act as a scalar
on the wave, whatever its size, and $w\wedge Fw$ would vanish.
The first step measures the departure from this situation by the
loss of length in the equation for $|w|$. The calculation applies
twice, first on sequences and then on tensors of two sequences.

\subsection{The norm and its flux}
Let $R$ be any contraction on a separable real Hilbert space, and consider
\begin{equation}\label{abstract}
 v_t+(\lambda+\eta R)v_x=s,\qquad v_x=h(\eta R)v+e .
\end{equation}
Assume $v,s,e$ are integrable and the equations hold weakly.
Set $\rho=|v|$ and, for $\rho>0$, set
\[
       n=v/\rho,\quad a=\ip{n}{Rn},\quad d=|(R-a)n|.
\]
Normalized quantities are set to zero at $v=0$. The scalar $a$ is
the best approximation to $R$ on the line generated by $v$,
in the sense that it minimizes $|(R-b)v|$ over $b\in\R$.
Then $|a|\le1$ and $(R-a)n\perp n$.
For $R=L$ and $v=w$ this gives
\[
           |w\wedge Fw|=\sqrt{2}\,\eta\rho^2 d .
\]
The norm balance below controls $\eta^2\rho d^2$. Direct use of
Cauchy--Schwarz to estimate the wedge would require control of
$\iint\rho^3$, which can be infinite even on a translating wave.
This is the reason to introduce a second spatial point.

\begin{lemma}\label{normlemma}
Under the hypotheses on $h$ in Proposition~\ref{intprop},
\begin{equation}\label{ordinary}
  \rho_t+\partial_x\big((\lambda+\eta a)\rho\big)
           +c\eta^2\rho d^2\le |s|+\eta|e| .
\end{equation}
Restrict the scalar approximation to $[-1/2,1/2]$ by setting
\begin{equation}\label{G}
      G_R(v)=\min_{|b|\le1/2}\frac{|(R-b)v|^2}{|v|},\qquad G_R(0)=0 .
\end{equation}
For a fixed small $\kappa>0$ and
$\psi(a)=\operatorname{sgn}(a)(|a|-1/2)_+^2$ one has
\begin{equation}\label{correct}
 \rho_t+\partial_x\big((\lambda+\eta a+\kappa\eta\psi(a))\rho\big)
             +c\eta^2 G_R(v)\le |s|+C\eta |e|.
\end{equation}
\end{lemma}

\begin{proof}
For each $k\ge1$ use
\[
 (R^k-a^k)v=\sum_{l=0}^{k-1}a^l R^{k-1-l}(R-a)v .
\]
The hypothesis on $h'(0)$ and the uniformly convergent differentiated
series for the terms of degree at least two yield
\begin{equation}\label{expandh}
 v_x=h(\eta a)v-\frac{\eta}{\beta}(R-a)v
                        +O(\eta^2\rho d)+e .
\end{equation}
Differentiating the flux in \eqref{abstract} gives
\[
 \rho_t+\partial_x((\lambda+\eta a)\rho)
          =\ip{n}{s}+\eta\ip{n_x}{Rv}.
\]
Indeed $\rho n_x$ is the projection of $v_x$ onto $n^\perp$.
Consequently the second term is
$-\eta^2\rho d^2/\beta+O(\eta^3\rho d^2)+O(\eta d|e|)$.
Since $d\le1$, this proves \eqref{ordinary}. Self-adjointness of
$R$ was never used.

Let $\ell=(|a|-1/2)_+$. The constrained minimum in \eqref{G}
is $\rho(d^2+\ell^2)$. It remains to control the second summand.
Equation \eqref{expandh} implies
\[
 |\rho_x-h(\eta a)\rho|+\rho|a_x|\le C(\eta\rho d+|e|).
\]
Where $\ell>0$, the sign in \eqref{hsmall} gives
$\operatorname{sgn}(a)h(\eta a)\le-c\eta$. Since $\psi'=2\ell$,
\begin{align*}
 \eta\partial_x(\rho\psi(a))
  &\le -c\eta^2\rho\ell^2+C\eta^2\rho\ell d+C\eta |e|\\
  &\le -c'\eta^2\rho\ell^2+C'\eta^2\rho d^2+C\eta|e|.
\end{align*}
Add a sufficiently small fixed multiple of this inequality to
\eqref{ordinary}. The original dissipation absorbs the last
quadratic error, proving \eqref{correct}.

For justification at zeros, both equations in \eqref{abstract}
give first weak derivatives in $L^1$. The norm, the two fluxes
and $G_R$ extend as Lipschitz functions through zero by homogeneity
and bounded first derivatives on the unit sphere. Along almost every absolutely
continuous slice the derivatives of $v$ vanish almost everywhere
on its zero set, as is seen on a countable orthonormal basis.
The same is true of the scalar compositions. This proves the
inequalities also in distributions.
\end{proof}

\subsection{Different families}
Apply \eqref{ordinary} with $R=L$ and $v=w_i$. Write $\rho_i=|w_i|$,
$b_i=\lambda_i+\eta a_i$ and $d_i=|s_i|+\eta|e_i|$. Integration
in space gives the mass bound in \eqref{intbound}. For $i<j$
choose $\eta$ small enough that
$b_j(t,y)-b_i(t,x)\ge c_*>0$ for all $x,y$. The slower wave of
family $i$ and the faster one of family $j$ approach each other
when the slower wave is on the right. This suggests the ordered
integral
\[
              Q_{ij}=\iint_{x>y}\rho_i(t,x)\rho_j(t,y)\dd x\dd y .
\]
The two balance inequalities give
\begin{align*}
 Q_{ij}'(t)
 &\le \int(b_i(t,x)-b_j(t,x))\rho_i(t,x)\rho_j(t,x)\dd x\\
 &\quad +M\big(\|d_i(t)\|_1+\|d_j(t)\|_1\big).
\end{align*}
To obtain the boundary term, replace the indicator of $x-y>0$
by a smooth increasing approximation. Its derivatives in $x,y$
are opposite. The one-dimensional $W^{1,1}$ representatives give
the trace for almost every time, and the negative sign permits
Fatou's lemma. One can first insert spatial cutoffs and then
remove them by the mass bound. Positivity of $Q_{ij}$ now gives
\begin{equation}\label{cross}
          \sum_{i<j}\iint \rho_i\rho_j\le C(M^2+M D_\eta).
\end{equation}

\subsection{One family at two spatial points}
Fix a family and suppress its index. Define
\begin{equation}\label{twopoint}
 \begin{split}
   L_1&=L\otimes I,\qquad L_2=I\otimes L,\\
   Z(t,x,y)&=\eta(L_2-L_1)\big(w(t,x)\otimes w(t,y)\big).
 \end{split}
\end{equation}
Thus $Z(t,x,x)=w(t,x)\wedge Fw(t,x)$. The aim is the
more precise estimate
\begin{equation}\label{tracegoal}
 \iint|Z(t,x,x)|\dd x\dd t
 \le C\big(\eta^{-1}\|Z(0)\|_{L^1(\R^2)}+M D_\eta\big).
\end{equation}
To see why \eqref{correct} is useful, consider the diagonal. There
$V=Z(t,x,x)$ is skew under interchange of the factors. In the
matrix of its coefficients, row zero and column zero have equal
squared norm and intersect at a zero entry. Dropping row zero
therefore gives $|L_1 V|^2\ge |V|^2/2$. Consequently
\begin{equation}\label{skew}
             G_{L_1}(V)\ge (1/\sqrt2-1/2)^2 |V| .
\end{equation}
The restriction in the minimization matters. For
$p_r=(1,r,r^2,\ldots)$ and $V=p_r\wedge p_s$ one has
$Lp_r=rp_r$. If $r=1-a$, $s=1-a/2$ and $a\downarrow0$, the
normalized inner product
$\sqrt{(1-r^2)(1-s^2)}/(1-rs)$ tends to $2\sqrt2/3<1$.
Thus $|(L_1-I)V|/|V|\to0$. An unrestricted minimum could fail to
control the trace even on these elementary tensors.

\smallskip
\noindent\emph{The estimate on the plane.}
The operator $\eta(L_2-L_1)$ commutes with each shift.
Consequently the equations for $w$ give
\begin{equation}\label{Zequations}
 \begin{split}
 Z_x&=h(t,x,\eta L_1)Z+E_1,\qquad
 Z_y=h(t,y,\eta L_2)Z+E_2,\\
 Z_t&+(\lambda+\eta L_1)Z_x+(\lambda+\eta L_2)Z_y=S_0 .
 \end{split}
\end{equation}
In \eqref{twopoint} replace the first or the second copy of $w$
by $e$ to obtain $E_1$ or $E_2$, respectively. Make the same
two replacements with $s$ and add to obtain $S_0$.
Since $\|\eta(L_2-L_1)\|\le2\eta$, it follows that
\begin{equation}\label{tensorcost}
   \iiint\big(|S_0|+\eta|E_1|+\eta|E_2|\big)\le4\eta M D_\eta .
\end{equation}
In this subsection triple integrals are over $[0,T]\times\R^2$.

Let $\rho=|Z|$ and $a_j=\ip{Z}{L_j Z}/\rho^2$ away from zero.
Apply the proof of Lemma~\ref{normlemma} in both spatial variables.
There is just one time derivative, and each spatial term contributes
its own flux and dissipation. With $x_1=x,x_2=y$, this gives
\begin{multline*}
 \rho_t+\sum_{j=1}^2\partial_{x_j}
       \big((\lambda+\eta a_j+\kappa\eta\psi(a_j))\rho\big)
   +c\eta^2\sum_{j=1}^2G_{L_j}(Z)\\
 \le |S_0|+C\eta(|E_1|+|E_2|).
\end{multline*}
The product rules hold on almost every slice by the stated
$L^1$ hypotheses and the bound on $M$. The fluxes are bounded by
$C|Z|$. Integration on the plane using expanding cutoffs gives
\begin{equation}\label{plane}
 \sup_{t\le T}\|Z(t)\|_1
       +\eta^2\iiint\sum_{j=1}^2 G_{L_j}(Z)
 \le C\big(\|Z(0)\|_1+\eta M D_\eta\big).
\end{equation}

\noindent\emph{The restriction to the diagonal.}
Let $b$ minimize the expression in \eqref{G} for $L_1$ and $Z$.
Thus
\[
 b=\max(-1/2,\min(a_1,1/2)),\qquad p=(L_1-b)Z .
\]
In differentiating the minimum with respect to
$y$ one may hold $b$ fixed. The derivative in $b$ vanishes at an
interior minimum, and outside the interval the minimizer is
constant. The first derivatives of the value agree at the endpoints.
By commutation,
\[
       (L_1-b)Z_y=h(t,y,\eta L_2)p+(L_1-b)E_2 .
\]
The operator multiplying $p$ has norm $O(\eta)$ by
\eqref{hsmall}. Where $Z\ne0$, the derivative of the minimum is
\[
  \frac{2\ip{p}{(L_1-b)Z_y}}{|Z|}
          -\frac{|p|^2\ip{Z}{Z_y}}{|Z|^3}.
\]
Using $|p|\le2|Z|$ and the equation for $Z_y$ gives
\begin{equation}\label{commtrace}
             |\partial_y G_{L_1}(Z)|\le C\eta G_{L_1}(Z)+C|E_2| .
\end{equation}
This step keeps the dissipation itself on the right. Replacing it
by the full norm of $Z$ would lose control of the time integral.

For almost every $(t,x)$ the function $y\mapsto G_{L_1}(Z(t,x,y))$
belongs to $W^{1,1}(\R)$ and vanishes at infinity.
Integrating \eqref{commtrace} from $x$ to $+\infty$ and using
\eqref{skew} yields
\[
       \iint |Z(t,x,x)|\dd x\dd t
       \le C\eta\iiint G_{L_1}(Z)+C\iiint|E_2|.
\]
Equations \eqref{plane} and \eqref{tensorcost} prove
\eqref{tracegoal}. Since $\|Z(0)\|_{L^1(\R^2)}\le2\eta M^2$,
summing over the families and adding \eqref{cross} finishes the
proof of Proposition~\ref{intprop}.

\section{Regularity from a provisional variation bound}\label{energy}

It remains to construct sequences satisfying the hypotheses
of Proposition~\ref{intprop}. The construction requires coefficients with several
bounded derivatives, uniformly on the whole time interval. The
variation supplies the low frequencies. At high frequencies a
single cross term in the energy gives control even on the kernel
of the viscosity matrix.

Throughout Sections~\ref{energy}--\ref{close}, let $u$ be a smooth
solution on $[0,T]$ with the data of Theorem~\ref{main}. Fix $K\ge1$
and suppose
\begin{equation}\label{trial}
       \sup_{0\le t\le T}\|q(t)\|_1\le K\delta=:\zeta .
\end{equation}
All constants below are independent of $K,T,\delta$ once $\zeta$
is sufficiently small. The notation $\lesssim$ permits a constant
depending on the fixed system, $C_0$ and previously fixed auxiliary
parameters. Consider the class of solutions of
Proposition~\ref{exist}. By preservation of the left limit,
$\|u-u_*\|_\infty\le\delta+\zeta\le2\zeta$,
since the initial left state is at distance at most $\delta$
from $u_*$.

\subsection{The diffused directions}
Let $Q$ be the projection onto $\ker B$ orthogonal for the inner
product induced by $S$. Write $\Pd=I-Q$ and let $B^\#$ be the
inverse of $B$ on $\ran B$, extended by zero on $\ker B$. Uniform
separation of the positive spectrum from zero makes these matrices
smooth. In particular,
\begin{equation}\label{proj}
 B^\# B=\Pd,\quad v\trp SBv\asymp|\Pd v|^2,\quad
 DB[k]Q=-B\,DQ[k].
\end{equation}
The last identity follows by differentiating $BQ=0$. In particular
$DB[k]$ maps the kernel into the range. If a matrix $G$ takes values
in the range, then $v\trp SG=(\Pd v)\trp SG$. This permits integration
by parts even if the differentiated variable lies in the kernel.

For $0<\alpha\le1$ let
\[
 \rho_j(x)=(1+\alpha^2(x-j)^2)^{-1},\qquad
 N_j(v,k)^2=\sum_{l=0}^k\|\rho_j\partial_x^l v\|_2^2.
\]
Omit $k$ when it is zero. Then
$|\partial_x^l\rho_j|\le C_l\alpha^l\rho_j$ and
$\sum_jN_j(v,k)\asymp_\alpha\|v\|_{X^k}$. Indeed a unit cell sees
its own weight bounded below, and the upper bounds on all translated
cells form a summable sequence. Write
\[
 D_j(v,k)^2=\sum_{l=0}^k\|\rho_j\Pd\,\partial_x^{l+1}v\|_2^2 .
\]

\begin{proposition}\label{regular}
Under \eqref{trial}, if $\zeta$ is sufficiently small, then
\begin{equation}\label{regbound}
                      \sup_{t\le T}\|q(t)\|_{X^4}\le C\zeta .
\end{equation}
In particular the derivatives of $u$ of spatial orders one through
four and of $u_t$ of spatial orders zero through two are uniformly
$O(\zeta)$.
\end{proposition}

\begin{proof}
Assume first that $\sup_t\|q(t)\|_{X^4}\le\zeta_0$ for a small fixed
$\zeta_0$. Put $\omega=\zeta+\zeta_0$. The asserted coefficient bounds
hold with $\omega$ in place of $\zeta$ by the one-dimensional Sobolev
inequality and $u_t=-Hq$. Let $q_l=\partial_x^l q$ and set
\[
             I_j=\frac12\sum_{l=0}^4\int\rho_j^2 q_l\trp S q_l\dd x .
\]
The first estimate is
\begin{equation}\label{symen}
              I_j'+cD_j(q,4)^2\le C(\alpha+\omega)I_j .
\end{equation}
For $v=q_l$ the terms of order above $l$ in the equation for $v$ give
\begin{align}
 v_t={}&-Av_x+Bv_{xx}+(l+1+\theta)B_xv_x
                    +\theta DB[v_x]q+b_l,\label{product}\\
 &\|\rho_j b_l\|_2\le C\omega N_j(q,4).\notag
\end{align}
For $l=0$ in divergence form, the two distinct differentiated factors
in $B_xq$ give $B_xq_x$ and $DB[q_x]q$. The general formula follows
by expanding $\partial_x^{l+1}(Bq_x)$ or
$\partial_x^{l+2}(Bq)$. In each remaining nonlinear term the sum
of the derivative orders of the slope factors is at most $l+1$ and
each order is at most $l$. Place the largest one in weighted $L^2$
and all the others in $L^\infty$.

Pair \eqref{product} with $\rho_j^2 Sv$. The symmetric transport
and $S_t$ cost $C(\alpha+\omega)I_j$. Diffusion gives the
dissipation in \eqref{symen}. Terms involving $Bv_x$ or
$B_x\Pd v_x$ cost $C(\alpha+\omega)I_j^{1/2}D_j(q,4)$.
For $G=B_xQ$ use \eqref{proj}. For $\theta=1$ the additional
matrix $Gv_x=DB[v_x]q$ is range-valued since the range is fixed.
In both cases
\begin{equation}\label{move}
 \int \rho_j^2 v\trp SGv_x
 =-\int \rho_j^2(\Pd v_x)\trp SGv-\int v\trp(\rho_j^2SG)_x v .
\end{equation}
Here and below integrals without a differential in spatial energy
calculations are in $x$. The right side costs at most
$C\omega(I_j^{1/2}D_j(q,4)+I_j)$. The derivative of $SB$ in the
principal integration by parts is treated by the same splitting.
Young's inequality proves \eqref{symen}.

\noindent\emph{Recovering the undiffused derivatives.}
The missing estimate is on all components of $q_4$. In the eigenbasis
of $A_*$ introduce a skew matrix $L_0$ and a positive diagonal matrix
$\Delta$ by
\[
 (L_0)_{ij}=\frac{2(B_*)_{ij}}{\lambda_j-\lambda_i}\quad(i\ne j),
 \qquad (L_0)_{ii}=0,\qquad \Delta=\diag(\beta_i).
\]
Then $\sym(L_0 A_*)=B_*-\Delta$, where
$\sym M=(M+M\trp)/2$. Add a small multiple of the corresponding
cross term,
\[
          \mathcal E_j=I_j+\vartheta\int\rho_j^2 q_3\trp L_0q_4 .
\]
It is equivalent to $I_j$. Since $q_4=\partial_xq_3$, the derivative
of the integral equals
\[
  2\int\rho_j^2 q_{3,t}\trp L_0 q_4
        -\int(\rho_j^2)'q_3\trp L_0 q_{3,t}.
\]
The frozen transport contributes
$2\int\rho_j^2 q_4\trp(B_*-\Delta)q_4$. All remaining terms cost
\[
 C(\alpha+\omega)I_j+
 C\bigl(\|\rho_j q_4\|_2+\alpha I_j^{1/2}\bigr)
                                  \|\rho_j\Pd q_5\|_2 .
\]
Indeed the remainder in $q_{3,t}+A_*q_4-Bq_5$ has weighted norm
at most $C\omega I_j^{1/2}$. Replace $B_*$ in the positive quadratic
term by $SB+O(\zeta)$. After multiplication by $\vartheta$,
\eqref{symen} absorbs that term and the product with $\Pd q_5$,
using half the negative $\Delta$ term. Fix $\vartheta$ sufficiently
small. This yields
\begin{equation}\label{comp}
      \mathcal E_j'+c\|\rho_j q_4\|_2^2
                      \le C(\omega+\alpha)\mathcal E_j .
\end{equation}

\noindent\emph{Summing the local energies.}
It remains to recover the low derivatives from the variation. For
small $\alpha$,
\[
 \mathcal E_j\le C\|\rho_jq_4\|_2^2+
                     C\sqrt{\mathcal E_j}\,\|\rho_j q\|_1 .
\]
In fact $\mathcal E_j\asymp\|\rho_j q\|_{H^4}^2$, which is bounded
by the square norms of orders zero and four. Use
$\|\rho_j q\|_2^2\le\|\rho_j q\|_\infty\|\rho_j q\|_1$ and absorb
the $O(\alpha^2\mathcal E_j)$ from derivatives of the weight.
Inserting this inequality into \eqref{comp} and dividing by the
regularized square root yields in integrated form
\[
 (\sqrt{\mathcal E_j})'+c'\sqrt{\mathcal E_j}
                         \le C\|\rho_j q\|_1 .
\]
One may first use $(\mathcal E_j+\tau^2)^{1/2}$ and let
$\tau\downarrow0$ for each $j$ on the finite strip. Integrate with
the exponential factor and then sum in $j$. Since
$\sup_x\sum_j\rho_j(x)<\infty$, \eqref{prep} and \eqref{trial}
give \eqref{regbound}. Taking $\zeta$ small improves the bound by
$\zeta_0$ and finishes the continuity argument.
\end{proof}

\subsection{The estimate for prescribed coefficients}
The same computation applies to a linear equation $Ev=b$
with prescribed coefficients. For $k\le2$ the expansion has
$(l+1+\theta)B_x\partial_x^{l+1}v$ as its only extra derivative
besides transport and principal diffusion. All derivatives falling
on $B$ are now prescribed. Thus the proof of \eqref{symen}, without
the compensating term, gives
\begin{equation}\label{linear}
 I_{j,k}'+cD_j(v,k)^2
 \le C(\zeta+\alpha)I_{j,k}+C\sqrt{I_{j,k}}\,N_j(b,k),
\end{equation}
where $I_{j,k}$ is the symmetric energy up to order $k$ for $v$.
It holds as well for sequences of columns, by summing their energies.
The construction and continuation of smooth solutions used here are
justified in Section~\ref{local}.

\section{The resolvent and the splitting of frequencies}\label{lift}

The construction will be used twice. For the variation bound the
input is $p=q$ and $Ep=0$. For stability it is a perturbation with
$Ep=b$, where only an integral bound for $b$ will be available.
In both cases the sum of the zeroth moments must be exactly $p$.
We first establish the decay estimate used to solve the second
equation of \eqref{skcut}.

\subsection{The two operators}
Keep \eqref{trial} and the bounds of Proposition~\ref{regular}.
Fix $\eta$ so small that the closed disks of radius $3\eta$ about
the $\lambda_i$ are disjoint. In the notation of \eqref{skcut},
\begin{equation}\label{Bsplit}
 \begin{aligned}
 \mathcal B v&=(A^\circ-A_*)v-(B-B_*)v_x\\
  &=(A-A_*+(1-\theta)B_x)v-\partial_x((B-B_*)v),\\
 E&=E_*+\partial_x\mathcal B .
 \end{aligned}
\end{equation}
In operator products the derivative acts on everything to its right.
Take a real even $\chi\in C^\infty_c(\R)$ equal to one on
$|\xi|<r$ and supported in $|\xi|<2r$, where
$2r\|B_*\|<\eta/8$. Write $\chi,\Psi=I-\chi$ also for the
spatial multipliers. No projection identity is used.

For $|z-\lambda_i|\ge 3\eta/4$ for every $i$, put
\[
 \cR_z=(z-A_*)^{-1},\qquad
 \widehat{\mathcal L_z v}(\xi)=
       \chi(\xi)(z-A_*+\mathrm i\xi B_*)^{-1}\widehat v(\xi).
\]
The inverse is needed only on the support of $\chi$. There
$\|\xi B_*\cR_z\|<1/2$, so the Neumann series and differentiation
in $\xi$ give uniform bounds of every order on the symbol.
The kernels of $\mathcal L_z$ and all their spatial derivatives
thus admit common rapidly decreasing majorants. In particular,
for each fixed $l$,
\begin{equation}\label{lowgain}
 \|\mathcal L_z v\|_{X^l}\le C_l\|v\|_X,\qquad
 \|\mathcal L_z\mathcal B v\|_{X^l}
 +\|\chi\partial_x\mathcal B v\|_{X^l}\le C_l\zeta\|v\|_X .
\end{equation}
Indeed use the second line of \eqref{Bsplit} to put the derivatives
on the kernels. The same proof applies to $\partial_x\mathcal L_z$.
A convolution with an integrable majorant is bounded on $X$ since
each translated unit interval meets at most two cells up to endpoints.

Call $v$ high if its Fourier transform vanishes on $|\xi|<r$.
The operator for the complementary frequencies is
\[
             E_{\rm h}=E_*+\Psi\partial_x\mathcal B
                      =E-\chi\partial_x\mathcal B .
\]
It preserves the high subspace in the sense that initial data and
forcing in this subspace give a solution there. Indeed on the
omitted interval the Fourier equation is homogeneous with frozen
coefficients.

To sum local energy estimates for a differentiated source, let
$I_a=[a,a+1]\cap[0,T]$, for integers $a\ge0$, omitting intervals
of zero length. In addition to $L^1(0,T;X)$ use the norm
\begin{equation}\label{slabs}
             [p]=\sum_{a,j}\sup_{t\in I_a}\|\rho_jp(t)\|_2 .
\end{equation}
It bounds both $\sup_t\|p(t)\|_X$ and $\|p\|_{L^1_t X}$, up
to a fixed constant. By $\|p\|_1\le\|p\|_X$ it also controls
the space-time integral of $|p|$.

\subsection{Decay away from zero frequency}
\begin{lemma}\label{highlemma}
For $0\le k\le2$, smooth high solutions of $E_{\rm h}v=a$ satisfy
\begin{equation}\label{energyW}
 \|v(t)\|_{X^k}\le Ce^{-ct}\|v(0)\|_{X^k}
       +C\int_0^t e^{-c(t-s)}\|a(s)\|_{X^k}\dd s .
\end{equation}
If $v$ is high and $E_{\rm h}v=\Psi(a+\partial_x d)$ with $\Pd d=d$, then
\begin{equation}\label{highflux}
 [v]+\|\Pd v_x\|_{L^1_t X}
 \le C\big(\|v(0)\|_X+\|a\|_{L^1_t X}+[d]\big).
\end{equation}
The cutoff is fixed, then $\alpha$ and $\zeta$ are taken
sufficiently small. The constants are independent of $T$. Both estimates hold for
Hilbert space valued columns.
\end{lemma}

\begin{proof}
The term $\chi\partial_x\mathcal B v$ is small even in the local
energy. In fact
\[
 \frac{\rho_j(x)}{\rho_j(y)}\le C(1+|x-y|^2),\qquad
 \left|\frac{\rho_j(x)}{\rho_j(y)}-1\right|
 \le C\alpha|x-y|(1+|x-y|).
\]
The first bound gives \eqref{lowgain} with $N_j$ in place of
the cell norms. The second gives
$\|[\chi_0,\rho_j]w\|_2\le C\alpha\|\rho_jw\|_2$ for every
fixed smooth compactly supported symbol $\chi_0$.

Use $L_0,\Delta$ from Section~\ref{energy} and the multipliers
\[
 \mathcal K(\xi)=\frac{\mathrm i\xi L_0}{1+\xi^2},
 \qquad \Lambda(\xi)=\frac{|\xi|}{\sqrt{1+\xi^2}} .
\]
For $y_l=\rho_j\partial_x^l v$, $0\le l\le k$, one has
\begin{equation}\label{hole}
                     \|y_l\|_2\le C_r\|\Lambda y_l\|_2 .
\end{equation}
Indeed choose $\chi_0$ supported in $|\xi|<r$ and equal to one
near zero. Then $\chi_0 y_l=[\chi_0,\rho_j]\partial_x^l v$,
while $|1-\chi_0|\le C_r\Lambda$. Absorb the commutator for
small $\alpha$.

Add $\frac{\vartheta}{2}\sum_l\langle y_l,\mathcal K y_l\rangle$
to $I_{j,k}$ in \eqref{linear}, using the real part of the
$L^2$ pairing for complex columns. The multiplier is self-adjoint,
so the resulting energy $\mathcal H_j$ is equivalent to
$N_j(v,k)^2$ for small $\vartheta>0$. Write $N=N_j(v,k)$,
$D=D_j(v,k)$. In the derivative of the added term, frozen transport
contributes, before multiplication by $\vartheta$,
\[
       \sum_l\langle\Lambda y_l,(B_*-\Delta)\Lambda y_l\rangle .
\]
The positive part is bounded by $C D^2+C(\zeta+\alpha)^2N^2$.
To see this even for a moving range, write $\Pd^*=\Pd(u_*)$,
where the superscript here denotes evaluation at the reference state.
For $y=y_l$,
\[
 \|B_*^{1/2}\Lambda y\|_2
 \le C\|\Lambda\Pd^* y\|_2
 \le C\|\partial_x(\Pd y)\|_2+C\zeta\|y\|_2 .
\]
Here $\|\partial_x(\Pd y)\|_2\le\|\Pd y_x\|_2+C\zeta\|y\|_2$.
Changing the projection under the bounded multiplier avoids
estimating the uncontrolled derivative $Qy_x$.

For clarity, the weighted differentiated equation has the form
\[
 (y_l)_t=-A_* (y_l)_x+B(y_l)_{xx}
          +G_l(y_l)_x+R_l+\rho_j\partial_x^l a ,
\]
where $\|G_l\|_{W^{1,\infty}}\le C(\zeta+\alpha)$ and
$\sum_l\|R_l\|_2\le C(\zeta+\alpha)N$. This follows by the
product rule as in \eqref{linear}, retaining the first derivatives
from the weight in $G_l$, and by the local version of \eqref{lowgain}.
Pairing $G_l y_x$ with $\mathcal K y$ costs
$C(\zeta+\alpha)\|y\|_2^2$ by integration by parts.
For diffusion, integrate once to obtain the terms
\[
 -\langle\partial_x\mathcal K y,B y_x\rangle
       -\langle\mathcal K y,B_x y_x\rangle .
\]
The first costs $C\|\Lambda y\|_2\|\Pd y_x\|_2$.
Integrate the second once more, at cost $C\zeta\|y\|_2^2$,
since $\partial_x\mathcal K$ is bounded and $B_{xx}=O(\zeta)$.
Use half the negative $\Delta$ term to absorb the mixed product,
leaving $C\vartheta D^2$ and
$C(\zeta+\alpha)N^2$ to absorb. Choose $\vartheta$ small compared
with the diffusion in \eqref{linear}, then $\alpha,\zeta$ small
using \eqref{hole}. This gives
\begin{equation}\label{highenergy}
 \mathcal H_j'+c(\mathcal H_j+D^2)\le C\sqrt{\mathcal H_j}\,N_j(a,k).
\end{equation}
Integrate the square root inequality and sum over $j$ for
\eqref{energyW}.

For \eqref{highflux} take $k=0$. Keep $\partial_x d$ intact and
put $-\partial_x\chi d$ in the ordinary forcing. This order matters
because $\Psi d$ need not lie in the moving range. The derivative
on $d$ can be integrated against $\rho_j^2 Sv$ by \eqref{proj}
and against $\rho_j\mathcal K(\rho_j v)$ by boundedness of
$\partial_x\mathcal K$. The cost is at most
$C(N+D)N_j(d)$. With $y_j=\sqrt{\mathcal H_j}$ and
$b_j=\|\rho_j\Pd v_x\|_2$, this yields
\begin{equation}\label{yineq}
       (y_j^2)'+c(y_j^2+b_j^2)
       \le C y_j N_j(a)+C N_j(d)^2 .
\end{equation}
On $I_n$ let $A_n=\int_{I_n}N_j(a)$ and
$D_n=\|N_j(d)\|_{L^2(I_n)}$ for a fixed $j$. Integration followed
by Young's inequality bounds $\sup_{I_n}y_j+\|b_j\|_{L^2(I_n)}$
by $C(y_j(n)+A_n+D_n)$. On a full interval retain the integrating
factor in \eqref{yineq}. The endpoint square is at most
\[
 e^{-c}y_j(n)^2+C\big(y_j(n)+A_n+D_n\big)A_n+C D_n^2 .
\]
Choose the coefficient of $y_j(n)^2$ in Young's inequality smaller
than $1-e^{-c}$. Taking square roots gives a recurrence with
coefficient strictly below one on $y_j(n)$. Sum the recurrence,
include the last partial interval by the supremum bound, and sum
in $j$. Since $|I_n|\le1$, it follows that
$\int_{I_n} b_j\le\|b_j\|_{L^2(I_n)}$ and
$D_n\le\sup_{I_n}N_j(d)$. This proves \eqref{highflux}.
\end{proof}

Section~\ref{local} constructs the linear solutions used here. We will also use \eqref{highflux} for
$(E+1)v=a+\partial_x d$ without any frequency condition. In this
case \eqref{linear} alone gives \eqref{yineq} with
$y_j=\sqrt{I_{j,0}}$, by the same integration against $Sv$.

\subsection{Construction on the circles}
Let $Ep=b$ with $p,b$ smooth and in $C([0,T];X^l)$ at every
order, as in the two applications. For
$|z-\lambda_i|\ge3\eta/4$ for all $i$, solve
\begin{equation}\label{eW}
 \begin{aligned}
 V&=Y+Z,\qquad Y=\mathcal L_z(p+\mathcal B V),\\
 E_*Z&=\Psi(\cR_z b-\partial_x\mathcal B V),\qquad
 Z(0)=\Psi\cR_z p(0).
 \end{aligned}
\end{equation}
Here $Y,Z$ denote the two parts of the contour function.
Only the moments of their sum will enter the scalar reduction.

Work on the closed subspace of $C([0,T];X^4)$ consisting of
$Y$ with spatial Fourier support in $|\xi|\le 2r$. Such a $Y$
belongs to $C([0,T];X^l)$ for every $l$, by applying a smooth
compactly supported multiplier equal to one on that interval.
For given $Y$ solve
\[
 E_{\rm h}Z=\Psi(\cR_z b-\partial_x\mathcal B Y)
\]
with the initial condition in \eqref{eW}. The prescribed coefficient
result of Proposition~\ref{exist} applies at every order.
By \eqref{regbound} and \eqref{Bsplit},
$\|\partial_x\mathcal B Y\|_{X^2}\le C\zeta\|Y\|_{X^4}$.
Thus \eqref{energyW} gives
\[
 \sup_t\|Z(t)\|_{X^2}
 \le C\left(\|p(0)\|_{X^2}+\|b\|_{L^1_tX^2}
                   +\zeta\sup_t\|Y(t)\|_{X^4}\right).
\]
For differences only the last term occurs. By \eqref{lowgain}
the first equation of \eqref{eW} now defines a contraction on
the chosen subspace. Iteration gives an analytic function of
$z$ in the exterior of the disks, preserving complex conjugation.
The estimates also hold with values in
$\bigoplus_i L^2(\Gamma_i,\dd\varphi/(2\pi))$, where $\varphi$
is the angle. Indeed the kernel majorants are uniform and the
equation for $Z$ has the same left hand side for every $z$.
In these estimates take the angular norm inside each cell norm.

The low part gains every spatial derivative by \eqref{lowgain}.
The equation for $Z$ therefore gives higher regularity on any
finite smooth strip, with constants allowed to depend on that
strip. Time differentiation is justified by solving
$(I-\mathcal L_z\mathcal B)Y=\mathcal L_z(p+\mathcal B Z)$
at each time, using $Z_t$ from \eqref{eW} and the bounded inverse
on $X$. At the initial time the same argument gives
\begin{equation}\label{startlift}
 V(0)=(I-\mathcal L_z\mathcal B(0))^{-1}
           (\mathcal L_z+\Psi\cR_z)p(0),\qquad
 \|V(0)\|_{X^1}\le C\|p(0)\|_{X^1}.
\end{equation}
In particular the bound here uses only one derivative of the
initial perturbation.

\subsection{The moments and their sum}
For a function $U(z)$ let $\mathcal M U$ denote the sequence
of integrals on the left of \eqref{geometric} with $U$ in place
of $V$. Put $W=\mathcal M V$ and
$(\iota b)_{ik}=\mathbf1_{\{k=0\}}\pi_i b$. Thus
$\mathcal M(\cR_z b)=\iota b$. Define
\begin{equation}\label{fg}
 f=(H-P)W,\qquad g=EW,\qquad G=g-\iota b .
\end{equation}
The operators $H,E$ act on the state columns and commute with
the speed operator $P$ on the indices.

\begin{proposition}\label{moments}
The sequences in \eqref{fg} are real and satisfy
\begin{equation}\label{rec}
             JW=p,\qquad Hp=J(PW+f),\qquad JG=0 .
\end{equation}
One has $\|W(0)\|_{X^1}+\|f(0)\|_X\le C\|p(0)\|_{X^1}$.
For $p=q$, $b=0$ one has in addition
\begin{equation}\label{smallW}
 \sup_{t\le T}\|W(t)\|_{X^2}\le C\zeta,\qquad
 \|W(0)\|_{X^1}+\|f(0)\|_X\le C\delta .
\end{equation}
\end{proposition}
\begin{proof}
The integrals select the Fourier coefficients of indices $-k-1$
on each circle, multiplied by $\eta$. Conjugation gives reality,
and Parseval transfers the estimates just proved to the sequence
norms. Use \eqref{startlift} for the initial bounds and
\eqref{regbound}, \eqref{prep} for \eqref{smallW}.

At infinity $\mathcal L_z=\chi/z+O(z^{-2})$ and
$\cR_z=I/z+O(z^{-2})$. The contraction is regular in $1/z$ at zero,
so $V=p_1/z+O(z^{-2})$. Deforming the sum of the circles to a
large circle gives $JW=p_1$. Comparing coefficients in \eqref{eW}
gives
\[
 p_1=\chi p+Z_1,\qquad
 E_*Z_1=\Psi(b-\partial_x\mathcal B p_1),\qquad Z_1(0)=\Psi p(0).
\]
But $E_*\Psi p=\Psi(b-\partial_x\mathcal B p)$. Their difference
$p_1-p=Z_1-\Psi p$ solves $E_{\rm h}(p_1-p)=0$ with zero data.
This proves the first equality of \eqref{rec}. Applying $H$ and
$E$ gives the other two since $J\iota=I$.
\end{proof}

Taking $Z(0)=0$ instead would leave a high remainder $p-JW$
solving the homogeneous equation with datum $\Psi p(0)$. The
initialization in \eqref{eW} incorporates this transient into
the waves. In general the low part already has nonzero moments
of positive order at time zero.

\subsection{Equations for the two errors}
The common source for the errors will be
\begin{equation}\label{commonforce}
               C_W=[E,H]W+(H-A_*)\iota b .
\end{equation}
Its second term is absent for the slope. We claim that if
$C_W=a+\partial_x d$ with $\Pd d=d$, then
\begin{equation}\label{damping}
 [f]+\|(\Pd f_x,G)\|_{L^1_t X}
 \le C\big(\|f(0)\|_X+\|a\|_{L^1_t X}+[d]\big).
\end{equation}
The estimate is for the sum of the two errors. The evolution
error need not be controlled pointwise by the profile error.

First work at a fixed $z$. Set
\[
 \mathfrak f=(H-z)V+p,\quad
 \mathfrak g=EV-\cR_z b,\quad
 C_z=[E,H]V+(H-A_*)\cR_z b .
\]
The signs give
$\mathcal M\mathfrak f=f$ and $\mathcal M\mathfrak g=G$.
In fact $\mathcal M(zV)=PW$ and $\mathcal M p=0$.
By \eqref{eW},
\[
 \mathfrak f=(H_*-z)Z+\Psi(p+\mathcal B V),\qquad
 \mathfrak g=E_*Y+\chi(\partial_x\mathcal B V-\cR_z b).
\]
The first expression is high, and the Fourier transform of the
second is supported in $|\xi|\le2r$. Define
\[
 T_z=E_*(p+\mathcal B V)
               +(z-H_*)(\partial_x\mathcal B V-\cR_z b).
\]
Commuting the frozen operators gives
$E_*\mathfrak f=\Psi T_z$ and $\mathfrak g=\mathcal L_z T_z$.
To identify $T_z$, subtract $(H_*-z)\mathfrak g$ from
$E_*\mathfrak f$. The result is $(\Psi+\chi)T_z=T_z$.
On the other hand $E\mathfrak f=(H-z)\mathfrak g+C_z$,
since $(H-z)\cR_z b+b=(H-A_*)\cR_z b$. Thus
\begin{equation}\label{Tidentity}
           T_z=C_z+\mathcal B\mathfrak g
                          -\partial_x\mathcal B\mathfrak f .
\end{equation}

Passing to moments in the first equation is immediate. The second
also requires an estimate for the nonnegative Fourier modes of $T_z$
on each circle. By \eqref{rec} and the expansion at infinity,
$V=p/z+O(z^{-2})$, so $\mathfrak f=O(z^{-1})$. Thus
\eqref{Tidentity} shows that $T_z$ is analytic in the exterior and
vanishes at infinity.
Every such function $U$ analytic down to slightly smaller circles
has the expansion
\begin{equation}\label{synthesis}
 U(z)=\sum_{i=1}^n\sum_{k\ge0}
       \frac{\eta^k(\mathcal M U)_{ik}}{(z-\lambda_i)^{k+1}}
       =:(\mathcal S\mathcal M U)(z).
\end{equation}
Indeed expand the Cauchy kernel on the smaller circles.
On $\Gamma_i$ the series from the same center has angular $L^2$
norm equal to $1/\eta$ times its sequence norm. Each other center
is bounded by Cauchy--Schwarz and a geometric sum, since
$|z-\lambda_j|\ge2\eta$ there for $j\ne i$. Thus $\mathcal S$
is bounded from the sequence space to the angular space and
commutes with spatial differentiation.

Write $\mathcal L=\mathcal M\mathcal L_z\mathcal S$.
The two equations in sequence form are exactly
\begin{equation}\label{ef}
 \begin{aligned}
 G&=\mathcal L(C_W+\mathcal B G-\partial_x\mathcal B f),\\
 E_{\rm h}f&=\Psi(C_W+\mathcal B G).
 \end{aligned}
\end{equation}
The first equation gains derivatives. By \eqref{lowgain},
also valid for $\mathcal L$ by the angular bounds, one has
\[
 \|G\|_{X^1}\le C(\|a\|_X+\|d\|_X)
                     +C\zeta(\|G\|_X+\|f\|_X).
\]
All derivatives on the right of the first equation in \eqref{ef}
can be moved to the kernels by \eqref{Bsplit}. Absorb the term
in $G$ and integrate in time. In the high equation
$\|\mathcal B G\|_X\le C\zeta\|G\|_{X^1}$. Hence
\eqref{highflux} bounds $[f]+\|\Pd f_x\|_{L^1_t X}$ by the
right hand side of \eqref{damping} plus $C\zeta\|G\|_{L^1_t X^1}$.
A final absorption proves \eqref{damping}, even with $G$ measured
in $L^1_t X^1$.

\subsection{A check on traveling profiles}
Suppose $q\ne0$ comes from a smooth traveling profile of speed
$\sigma$ satisfying the strip hypotheses. Its speed necessarily
lies inside one of the chosen intervals. Indeed the unweighted
symmetric energy of $q$ is constant by translation. Apply
\eqref{linear} with weight one at order zero and with $b=0$.
This gives $\|\Pd q_x\|_2^2\le C\zeta\|q\|_2^2$. Since
\[
           (A_*-\sigma)q=(A_*-A^\circ)q+Bq_x ,
\]
symmetry of $A_*$ gives $\min_i|\lambda_i-\sigma|\le C\sqrt\zeta$,
which is less than $\eta/2$ for small data.

For $V^{\rm ex}=q/(z-\sigma)$, the functions $\chi V^{\rm ex}$
and $\Psi V^{\rm ex}$ solve both equations of \eqref{eW} with
$p=q$, $b=0$ and high initial value $\Psi V^{\rm ex}(0)$.
Let $\Delta Y,\Delta Z$ denote the differences from this pair.
By \eqref{lowgain},
\[
 \|\Delta Y(t)\|_{X^4}\le C\zeta\|\Delta Z(t)\|_{X^2},\qquad
 E_{\rm h}\Delta Z=-\Psi\partial_x\mathcal B\Delta Y .
\]
Consequently the forcing has $X^2$ norm at most
$C\zeta^2\|\Delta Z(t)\|_{X^2}$. Apply \eqref{energyW} after
multiplication by $e^{ct/2}$ and take the supremum up to time
$t$. Absorption and the angular estimate show that the difference
of $W$ from the geometric moments \eqref{geometric} is bounded in
$X^2$ by $Ce^{-ct/2}\|\Psi q(0)\|_{X^2}$. Thus the choice of high
initial data has finite cost even on a wave that travels forever.

\section{One scalar sequence per family}\label{graph}

For a first illustration, take $A=A_*$ and $B=I$. In family $i$
the profile equation reads
\[
           W_{i,x}=(A_*-\lambda_i-F)W_i-f_i .
\]
The component $w_i=r_i\trp W_i$ satisfies
$w_{i,x}=-Fw_i-r_i\trp f_i$. Each other component satisfies
a spatial equation with coefficient $\lambda_j-\lambda_i-F$.
Since $\|F\|=\eta<|\lambda_j-\lambda_i|$, integration from one
end of the line gives that component in terms of $f_i$ with an
exponentially decaying kernel. Only $w_i$ can persist in the
absence of a source.

For the variable system, the construction requires a direction $R_i$ for this
persistent component and a scalar equation for its amplitude.
Two features of singular diffusion affect the construction.
Only the range of $B$ gives a spatial equation. In the kernel,
most components can be eliminated algebraically, but at a
resonance the evolution in time is essential.

\subsection{Coordinates and the choice of amplitude}
Fix a family and suppress its index. Write $\lambda=\lambda_i$,
$r=r_i$, $\beta=\beta_i$, $P_i=\lambda+F$. In this section $W,f,g$
refer to this family. Subscripts 1 and 2 on state columns below
indicate the kernel and range blocks, respectively. Use fixed orthonormal coordinates in which
$B_*=\diag(0,b_*)$ with $b_*>0$. Take a smooth $S$-orthonormal
frame $U(u)$ for the kernel followed by the range, with $U_*=I$.
One obtains it by projecting the frozen bases and normalizing their
Gram matrices. Put
\[
 \begin{gathered}
 v=U^{-1}W,\quad \phi=U^{-1}f,\quad
 \Gamma_a=U^{-1}\partial_a U\quad(a=t,x),\\
 B'=U^{-1}BU=\diag(0,b),\qquad \Ah=U^{-1}A^\circ U-B'\Gamma_x .
 \end{gathered}
\]
The matrix $b$ is symmetric positive definite. Direct substitution
gives
\begin{align}
 (\Ah-B'\partial_x-P_i)v&=\phi,\label{vprofile}\\
 v_t+\partial_x(P_iv+\phi)&=\ell,\qquad
 \ell=U^{-1}g-\Gamma_t v-\Gamma_x(P_iv+\phi).\label{vtime}
\end{align}
The first diagonal block $\Ah_{11}$ equals $(U^{-1}AU)_{11}$.
Indeed the frame derivative is killed by the zero block of $B'$,
and for $\theta=1$ the image of $B_x$ lies in the fixed range.
Consequently $\Ah_{11}$ is symmetric and depends only on $u$.

Write $r=(r_1,r_2)$ in this block splitting. The row
\begin{equation}\label{amplitude}
        c=(0,c_2)=\beta^{-1}r\trp B_*,\qquad w=cv
\end{equation}
satisfies $cr=1$ and sees only components whose spatial derivative
is available. In particular
\begin{equation}\label{scalartrans}
 w_t+P_iw_x=s,\qquad s=c(\ell-\phi_x),\qquad
 |s|\le C(|\ell|+|\Pd f_x|+|f|).
\end{equation}
The last bound uses $cU^{-1}Q=0$. A useful check is the geometric
sequence on a profile. Since $\Gamma_t=-\sigma\Gamma_x$ and
$P_i v=\sigma v$, the two frame terms cancel in \eqref{vtime}.
Then $\ell=s=0$ and $w\wedge Fw=0$.
The next step is the companion
equation for $w_x$.

\subsection{The reduction and the error norms}
Recall the norm \eqref{slabs}. It controls the errors in the
spatial equation, while the forcing of the transport equation
will be estimated in $L^1(0,T;X)$.

An analytic coefficient $a(d)=\sum a_k d^k$ on $|d|<d_0$ acts by
$a(F)v=\sum a_k F^kv$. In components
$(a(F)v)_l=\sum_{k\ge0}a_k\eta^k v_{l+k}$. Cauchy's estimate on an
intermediate circle gives boundedness for $\eta<d_0/2$. This
operation preserves products in their given matrix order. A bound
$O(\zeta+|d|)$ in the disk gives $O(\zeta+\eta)$ at $F$ by separating
the constant term.
For instance, a column $R(F)$ takes scalar sequences to sequences
of columns by this formula. A scalar $h(F)$ acts on the same
scalar sequences as the shift itself.

\begin{proposition}[Scalar reduction]\label{scalar}
There are a column $R(t,x,d)$ and a scalar $h(t,x,d)$, analytic
for $|d|<d_0$ and real for real $d$, with uniformly bounded values
and first spatial derivatives, such that
\begin{align}
 |R-r|&\le C(\zeta+|d|),&
 |h(0)|+|\partial_d h(0)+1/\beta|&\le C\zeta .\label{signh}
\end{align}
Here the argument zero refers to the speed offset. For small
$\eta,\zeta$ one has
\begin{align}
       W&=R(F)w+Y,\qquad w_x=h(F)w+e,\label{graphform}\\
 [Y]+[e]&\le C\big(\|W(0)\|_X+[f]+\|\ell\|_{L^1_t X}+\|s\|_{L^1_t X}\big).
                                                        \label{graphbound}
\end{align}
The constants and the disk are independent of $T$.
\end{proposition}

The proof has three stages. First identify the
coordinates in which the frozen equations separate. Next find
a direction solving the homogeneous equations in those coordinates.
Finally estimate the error of this description for the actual
wave. Readers interested in positive definite viscosity may omit
all rows belonging to the kernel and the entire transport equation
for the resonant coordinates.

\subsection{The frozen splitting}
At the frozen state decompose the kernel block into
$\ker(A_{11,*}-\lambda)$ and its orthogonal complement. Call
the former the resonant space. In this basis write
\begin{equation}\label{blocks}
 A_*-\lambda I=
 \begin{pmatrix}
  0&0&C_{\rm r}\\
  0&K_1&C_{\rm n}\\
  C_{\rm r}\trp&C_{\rm n}\trp&L_1
 \end{pmatrix},\qquad
 L_2=L_1-C_{\rm n}\trp K_1^{-1}C_{\rm n} .
\end{equation}
The inverse of $K_1$ exists by construction. Empty blocks are
omitted throughout. Denote by $p$ the constant row block selecting
the resonant coordinates of the first block and put $\xi_*=p r_1$.
Then
\[
 C_{\rm r}r_2=0,\qquad L_2r_2=-C_{\rm r}\trp\xi_* .
\]
The rows of $C_{\rm r}$ are independent. Otherwise an eigenvector of
$A_*$ at $\lambda$ would lie in $\ker B_*$. Thus, when present,
\begin{equation}\label{dt}
                  D_0=C_{\rm r} b_*^{-1} C_{\rm r}\trp>0 .
\end{equation}

Let $\Pi$ be the orthogonal projection for the $b_*$ inner product
onto
\[
 \mathcal Z=\ker C_{\rm r}\cap\{y:r_2\trp b_* y=0\}.
\]
The operator $L_{\mathcal Z}=\Pi b_*^{-1}L_2|_{\mathcal Z}$
is self-adjoint in that inner product and invertible. To see the
latter, suppose $L_{\mathcal Z}y=0$. Then $L_2y$ annihilates
$\mathcal Z$ and also $r_2$, by the identity for $L_2r_2$. Hence
$L_2y=-C_{\rm r}\trp a$ for some $a$. The vector
$(a,-K_1^{-1}C_{\rm n}y,y)$ belongs to $\ker(A_*-\lambda)$ and is
annihilated by $c$. Simplicity and $cr=1$ imply that it vanishes.

The three mutually orthogonal pieces of the range block, for the
$b_*$ inner product, are therefore
\[
 \operatorname{span}\{r_2\},\qquad \mathcal Z,\qquad
                   \ran(b_*^{-1}C_{\rm r}\trp).
\]
The first carries the amplitude and the second has the invertible
spatial operator $L_{\mathcal Z}$. For a column $a=(a_1,a_2)$, the first row of \eqref{blocks}
determines the third piece through $C_{\rm r}a_2$. The remaining unknown
in the kernel is the resonant part of $a_1$.

For nearby states, choose the kernel columns of $U$ so that
\[
              p\Ah_{11}=M_0p,\qquad M_0=M_0\trp .
\]
Indeed the entire spectral cluster near $\lambda$ of the symmetric
compression has a smooth orthogonal projection, obtained by
integrating its resolvent around a fixed circle. Project and
orthonormalize the two frozen bases in this splitting. This changes
only the kernel columns of the original frame and is done separately
for each family. No individual choice of eigenvectors at crossings
inside a cluster is needed.

For $|d|$ small set $A_d=\Ah-(\lambda+d)I$. The coordinate map
\begin{equation}\label{coordinates}
      a\ \longmapsto\ (ca,\ p a_1,\ \Pi a_2,\ (A_da)_1)
\end{equation}
is an isomorphism onto the indicated product space, the third entry
taking values in $\mathcal Z$. At the frozen state and $d=0$ the
last entry determines $C_{\rm r}a_2$, which together with $ca,\Pi a_2$
determines $a_2$. The nonresonant part of $a_1$ follows by
$K_1^{-1}$. Perturbation gives the assertion and an analytic inverse
$\mathcal U_d$.

\subsection{The equations for the direction}
Define three linear functions of a column $a$ by
\begin{equation}\label{maps}
 \begin{split}
 H_d[a]&=c_2 b^{-1}(A_da)_2,\qquad
 G_d[a]=\Pi b^{-1}(A_da)_2,\\
 T_d[a]&=-p(\Ah_x a)_1-p\Ah_{12}b^{-1}(A_da)_2 .
 \end{split}
\end{equation}
The last row comes from the first block of \eqref{vtime}.
In fact $(P_i v+\phi)_1=(\Ah v)_1$ and
$b v_{2,x}=(A_Fv)_2-\phi_2$, so
\begin{align}
 w_x&=H_F[v]-c_2 b^{-1}\phi_2,\label{weq}\\
 (\Pi v_2)_x&=G_F[v]-\Pi b^{-1}\phi_2,\notag\\
 (\partial_t+M_0\partial_x)(p v_1)
       &=T_F[v]+p\ell_1+p\Ah_{12}b^{-1}\phi_2 .\label{ueq}
\end{align}
The spatial derivative of the first block has disappeared from
the right hand side. For the matrices in \eqref{resonexample}
and zero offset, the resonant coefficient in \eqref{dt} is
$D_0=1$, just as in the calculation in Section~\ref{outline}.

Seek a direction $\widehat r$ in the moving frame with $c\widehat r=1$
and vanishing first-block constraint. Use the two free coordinates
$\xi,y$ to write
\[
 \widehat r=\mathcal U_d(1,\xi,y,0),\qquad
 h=H_d[\widehat r],\qquad R=U\widehat r .
\]
Substitute $v=\widehat r w$, $w_x=hw$ and $w_t=-(\lambda+d)w_x$.
Here $d$ is an ordinary number. Requiring these
substitutions to preserve the equations for $\Pi v_2$ and $p v_1$
gives a system for the direction. Indeed,
\[
  \partial_x(yw)=(y_x+yh)w ,
\]
while applying $\partial_t+M_0\partial_x$ to $\xi w$ gives
$\big(\xi_t+M_0\xi_x+(M_0-(\lambda+d)I)\xi h\big)w$.
Thus prescribe
\begin{equation}\label{directions}
 \begin{split}
 y_x&=G_d[\widehat r]-yh,\\
 (\partial_t+M_0\partial_x)\xi
   &=T_d[\widehat r]-(M_0-(\lambda+d)I)\xi h,\qquad
        \xi(0,x)=\xi_* .
 \end{split}
\end{equation}
The initial choice for $\xi$ is independent of $W(0)$. Its cost
will enter \eqref{graphbound}.

\begin{proof}[Proof of Proposition~\ref{scalar}]
At frozen coefficients and $d=0$ the second block of
$\widehat r$ is $r_2+y$ and
\[
 ((A_*-\lambda)\widehat r)_2=C_{\rm r}\trp(\xi-\xi_*)+L_2 y .
\]
On the constraint, $H_0[\widehat r]=0$ at the frozen state, by
multiplication by $r\trp$. With $a=\xi-\xi_*$, the frozen right
sides of \eqref{directions} are consequently
\[
           L_{\mathcal Z}y,\qquad -D_0 a+N_0 y,\qquad
           N_0=-C_{\rm r} b_*^{-1}L_2|_{\mathcal Z}.
\]
This triangular system explains the two distinct inverse problems.

\noindent\emph{The two inverses.}
Let $\mathcal Y$ be the uniformly local spatial $H^2$ space, with
global weak derivatives and norm the supremum of the $H^2$ norms
on unit cells. The inverse
$\cG$ of $\partial_x-L_{\mathcal Z}$ on bounded functions has an
exponentially decaying kernel. Integrate the negative eigenvalues
from the left and the positive eigenvalues from the right, with
reversed sign. On $\mathcal Y$ apply the same integrable kernel
to the derivatives through order two. On the weighted $L^2$
spaces the bound follows from
$\rho_j(x)/\rho_j(y)\le C(1+|x-y|)^2$.

For the other inverse let $\cT b_0$ be the zero-data solution of
\[
             (\partial_t+M_0\partial_x+D_0)a=b_0 .
\]
Testing in the weight $\rho_j^2$ gives, for $k=0,2$,
\begin{equation}\label{transportgap}
 N_j(a(t),k)\le C e^{-ct}N_j(a(0),k)
       +C\int_0^t e^{-c(t-\tau)}N_j(b_0(\tau),k)\dd\tau .
\end{equation}
Indeed, symmetry costs only $O(\alpha+\zeta)$ in the weighted
energy, including the differentiated terms since the derivatives
of $M_0$ of orders one and two are $O(\zeta)$. The positive matrix
$D_0$ absorbs this cost. The same calculation gives uniqueness.
For existence one may cut off smooth data on expanding intervals
and solve the symmetric transport system by spatial regularization.
The order two energy gives compactness locally at order one,
and the same undifferentiated estimate on cones of slope greater
than $\|M_0\|_\infty$ gives finite propagation. Approximation on
compact sets and \eqref{transportgap} give the asserted inverse on
$L^\infty_t\mathcal Y$.

Here one can fix a weight scale $\alpha_0$ small enough for
\eqref{transportgap} using only the frozen coefficients.
At that scale $\sup_j N_j(\cdot,2)$ is equivalent to the
$\mathcal Y$ norm. This fixed equivalence is used in the
construction of the direction. The individual weighted estimates
remain uniform for $0<\alpha\le\alpha_0$ in the error bounds.

\smallskip
\noindent\emph{Construction of the direction.}
Subtract the frozen right sides above from \eqref{directions} and
call the resulting terms $P_y(a,y)$ and $P_a(a,y)$, respectively.
On the unit ball of $L^\infty_t\mathcal Y$ their norms and Lipschitz
constants are at most $C(\zeta+|d|)$. Indeed $\mathcal Y$ is a
multiplication algebra, $\mathcal U_d$ is a smooth matrix inverse,
and the coefficients of \eqref{maps}, through two spatial
derivatives, differ from the frozen ones by $O(\zeta+|d|)$.
The third derivative of $\Ah$ needed here is controlled by
Proposition~\ref{regular}. The iteration
\[
     y^+=\cG P_y(a,y),\qquad a^+=\cT\big(N_0 y^++P_a(a,y)\big)
\]
is therefore a contraction on that ball for a fixed sufficiently
small disk. Using $y^+$ in the second equation avoids a smallness
requirement on $N_0$. The iterates from zero are analytic in $d$
and converge uniformly, with limit $O(\zeta+|d|)$. Local $H^2$
embedding controls the first spatial derivatives. Only the time
derivative of $\xi$ is needed and it is supplied by its equation.

On the first-block constraint, \eqref{maps} gives
\[
      h=\beta^{-1}r\trp(A_*-\lambda-d)\widehat r+O(\zeta)
        =-d\,\beta^{-1}r\trp\widehat r+O(\zeta)
\]
uniformly on the disk. Here one replaces $b,\Ah$ by the frozen
matrices, inserting the missing first block at a cost $O(\zeta)$.
Cauchy's estimate applied to the error at zero proves
\eqref{signh}.

\noindent\emph{Comparison with the actual wave.}
Evaluate the coefficients at $F$ and write
\[
    b'=v-\widehat r(F)w,\quad a'=p b'_1,\quad y'=\Pi b'_2,
      \qquad e=w_x-h(F)w .
\]
Then $Y=Ub'$. From \eqref{coordinates} and \eqref{weq},
\[
 b'=\mathcal U_F(0,a',y',\phi_1),\qquad
 e=H_F[b']-c_2 b^{-1}\phi_2 .
\]
Hence pointwise, with $\omega_1=\zeta+\eta$,
\begin{equation}\label{alge}
 |b'|\le C(|a'|+|y'|+|\phi|),\qquad
 |e|\le C(\omega_1 |b'|+|\phi|).
\end{equation}
For the second inequality the frozen row $H_0$ annihilates the
homogeneous constraint. Subtracting \eqref{directions} multiplied
by $w$ from the two projected equations yields
\begin{align*}
 y'_x&=G_F[b']-\Pi b^{-1}\phi_2-y(F)e,\\
 (\partial_t+M_0\partial_x)a'
 &=T_F[b']+p\ell_1+p\Ah_{12}b^{-1}\phi_2\\
 &\quad -(M_0-P_i I)\xi(F)e-\xi(F)s .
\end{align*}
Here $P_i$ acts on the sequence index. The same frozen calculation
as above gives $G_F[b']=L_{\mathcal Z}y'$ and
$T_F[b']=-D_0a'+N_0y'$ up to errors bounded by
$C\omega_1(|a'|+|y'|)+C|\phi|$.

Apply $\cG$ at each time in each weighted space. Absorbing the
small multiple of $N_j(y')$ gives
\[
             N_j(y')\le C\omega_1 N_j(a')+C N_j(\phi).
\]
In \eqref{transportgap} at order zero the new forcing is thus
bounded by $C\omega_1 N_j(a')+C N_j(\phi,\ell,s)$, with tuple norms
denoting sums. Also $N_j(a'(0))\le C N_j(W(0))$. The convolution with the exponential maps $L^1_t$
to the sum of the suprema on the $I_a$, since the suprema of its
tail form a geometric series. Summing also in $j$ gives
\[
 [a']\le C\big(\|W(0)\|_X+\|(\phi,\ell,s)\|_{L^1_t X}\big)+C\omega_1[a'].
\]
Use absorption, the spatial estimate, and \eqref{alge} to obtain
\eqref{graphbound}. When the resonant space is zero, the entire
transport argument for $a'$ is absent.
\end{proof}

\section{Cancellation in the sources}\label{commsec}

From now on all norms are summed over the family index.
Two kinds of error are left. The profile error $f$ forces the
equations for the difference between $W_i$ and $R_i(F)w_i$.
Conversely, estimating the commutator that drives $f$ requires
this representation. The key observation is that every
term containing an error in the commutator carries an additional
factor of $\zeta$. This allows the estimates to be combined.

\begin{proposition}\label{sources}
Under \eqref{trial}, fix the radius and cutoff as above. With
the norm in \eqref{slabs}, set
\begin{equation}\label{Ndef}
 \mathcal N=\delta+[f]+[Y]+[e]+\|(\Pd f_x,g,s,\ell)\|_{L^1_t X}.
\end{equation}
For sufficiently small $\zeta$ one has
\begin{equation}\label{Nbound}
                         \mathcal N\le C(\delta+\cA) .
\end{equation}
\end{proposition}

The terms $[Y],[e]$ are controlled by Proposition~\ref{scalar}.
For $p=q$ one has $G=g$ and $C_W=[E,H]W$ in
\eqref{commonforce}--\eqref{damping}. We will estimate this
commutator and the derivatives of the frame by the same products
of wave amplitudes.

\subsection{An algebraic rule for products}
Let $Z$ stand for the finite collection
\[
 Z_{ij}=w_i\otimes w_j\quad(i<j),\qquad
 Z_{ii}=w_i\otimes Fw_i-Fw_i\otimes w_i .
\]
For a collection, use the sum of the component norms. In this
notation $\cA=\iint|Z|$. The spatial equation in \eqref{graphform}
implies
\begin{equation}\label{Zspace}
       |Z_x|\le C|Z|+C\zeta |e|,\qquad
       \|Z\|_{L^1_t X}\le C\cA+C\zeta\|e\|_{L^1_t X} .
\end{equation}
For the diagonal terms, $h_i(F)$ commutes with $F$, so the principal
derivative is $(h_i(F)\otimes I+I\otimes h_i(F))Z_{ii}$. The error
uses $\|w_i\|_\infty\le C\zeta$ from \eqref{smallW}. Apply
$\|v\|_{L^2(j,j+1)}\le C\int_j^{j+1}(|v|+|v_x|)$ to get the second
assertion.

The following identity explains the choice of tensors.
For a smooth matrix function $G$ define
\[
          \cD_G(V)=DG[m]V-DG[q]PV .
\]
Here $V$ is a family of sequence-valued columns and $P$ acts on
the family and sequence indices. On one geometric sequence
of speed $\sigma$, with $m=\sigma q$, the two terms cancel.
For general waves the failure of this cancellation is measured
by $Z$.

To compute the leading part let
$V_i=L_i(F)w_i$ with bounded analytic coefficients and put
\[
        q^0=J(Rw),\qquad m^0=JP(Rw),\qquad (Rw)_j=R_j(F)w_j .
\]
The term from family $j$ in component $i$ of
$DG[m^0]V-DG[q^0]PV$ is the image of
\begin{equation}\label{tensor}
        (P_j\otimes I-I\otimes P_i)(w_j\otimes w_i).
\end{equation}
Indeed the linear map in question sends $a\otimes b$ to
$DG[(R_j(F)a)_0]\,L_i(F)b$. Its $k$th output column is
\[
   \sum_{\mu=1}^n (R_j(F)a)_{0,\mu}\,
             \partial_{u_\mu}G(u)\,(L_i(F)b)_k .
\]
This map extends boundedly to the Hilbert tensor product, since
it is a finite sum of tensor products of a bounded functional
on the first factor with a bounded operator on the second.
Commutation of the analytic coefficients
with the shift gives \eqref{tensor}. For distinct indices the norm
is bounded by $C|Z_{ij}|$ with the indices reordered. For equal
indices the tensor is $-Z_{ii}$.

Reconstruction in \eqref{rec} gives
\[
          |q-q^0|+|m-m^0|\le C(|Y|+|f|).
\]
Replacing $V_i$ by $L_i(F)w_i$ plus an error $b_i$ therefore gives
\begin{equation}\label{rule}
      |\cD_G(V)|\le C|Z|+C\zeta(|Y|+|f|+|b|).
\end{equation}
For later differentiation it is useful to remember that the
leading term is an actual linear image of $Z$. Its coefficient has
a bounded spatial derivative when the $L_i$ do.

\subsection{The change of frame}
For the frame chosen for family $i$, $U_t=-DU[m]$ and $U_x=DU[q]$.
In \eqref{vtime} the two terms arising from $v$ and $P_iv$
therefore combine to
$U^{-1}(DU[m]v-DU[q]P_i v)$. Apply \eqref{rule} with
$L_i(F)=U^{-1}R_i(F)$. The remaining terms are $U^{-1}g$ and $-\Gamma_x\phi$,
where $|\Gamma_x|\le C\zeta$. With \eqref{scalartrans} this gives
\begin{equation}\label{ell}
 |\ell|\le C\big(|g|+|Z|+\zeta(|Y|+|f|)\big),\qquad
 |s|\le C\big(|\ell|+|\Pd f_x|+|f|\big).
\end{equation}

\subsection{The commutator for variable viscosity}
Since $E=\partial_t+\partial_x H$, one has
$[E,H]=H_t+[\partial_x,H]H$, where $H_t$ differentiates coefficients.
Substituting $HW=PW+f$ gives
\begin{equation}\label{comm}
 \begin{split}
 [E,H]W={}&-\cD_A(W)+DA[q]f\\
 &+\begin{cases}
 \cD_B(W_x)-DB[q]f_x,&\theta=0,\\
 \partial_x\big(\cD_B(W)-DB[q]f\big),&\theta=1 .
 \end{cases}
 \end{split}
\end{equation}
For instance, in nondivergence form the viscosity terms before
substitution are $DB[m]W_x-DB[q](HW)_x$. In divergence form
$H=A-\partial_x(B\,\cdot\,)$ places the outside derivative on the
entire difference.

The claim is that \eqref{comm} has the form $a+\partial_x d$, with
$\Pd d=d$ and
\begin{equation}\label{commbound}
 \begin{split}
 |a|&\le C|Z|+C\zeta\big(|Y|+|e|+|f|+|\Pd f_x|\big),\\
 |d|&\le C\zeta(|Y|+|f|).
 \end{split}
\end{equation}
The first line of \eqref{comm} follows from \eqref{rule}. In
nondivergence form the important point is to split $W_x$ before
using the graph. In detail,
\begin{align*}
 \Pd W_x&=B^\#\big((A-P)W-f\big),\\
 QW_x&=Q\big((R_x+Rh)w+Re+Y_x\big).
\end{align*}
All coefficients in the second line are evaluated at $F$ family
by family. The first line is an analytic coefficient times $w$
up to $O(|Y|+|f|)$. The second has the same structure up to
$O(|e|)$ and $QY_x$. Use \eqref{rule} for the analytic terms.
In $\cD_B(QY_x)$ the coefficient of $Y_x$ is a sum of
$DB[m]Q$ and $-DB[q]Q P$. By \eqref{proj} its image lies in
the range, and both it and its spatial derivative are $O(\zeta)$
by Proposition~\ref{regular}. For each such coefficient $G$, write
$GY_x=\partial_x(GY)-G_xY$. Treat $-DB[q]Qf_x$ identically.
Only the derivative $\Pd f_x$ remains in the ordinary source.

In divergence form first replace the three entries $m,q,W$ by
$m^0,q^0,Rw$ inside the derivative in \eqref{comm}. The difference,
including the term with $f$, is range-valued by (H3) and bounded
by $C\zeta(|Y|+|f|)$. Keep that difference inside the derivative.
The principal part is the bounded linear image of $Z$ identified
in \eqref{tensor}, with a bounded coefficient derivative. Its
ordinary derivative costs $C(|Z|+\zeta|e|)$ by \eqref{Zspace}.
This proves \eqref{commbound} in both cases. In particular no
estimate on $QY_x$ or $Qf_x$ by itself has entered.

\begin{proof}[Proof of Proposition~\ref{sources}]
Combine the estimates in the order in which the errors can be
eliminated. First, \eqref{damping}, \eqref{smallW} and
\eqref{commbound} give
\[
 [f]+\|(\Pd f_x,g)\|_{L^1_t X}
   \le C\big(\delta+\|Z\|_{L^1_t X}\big)+C\zeta\mathcal N .
\]
Indeed $[d]\le C\zeta([Y]+[f])$. Next \eqref{ell} bounds
$\|(\ell,s)\|_{L^1_t X}$ by the same expression. Finally
\eqref{graphbound} gives this bound for $[Y]+[e]$.
All the quantities are finite on a finite strip. For example
$W$ and $W_t$ are bounded in $X^2$ on the finite strip by the
smooth construction in Section~\ref{lift}. Integrating in time
on each unit interval gives summable local suprema for $W,W_x,W_{xx}$, and the bounded
coefficients in \eqref{graphform} then give the same conclusion
for $Y,e$.
Inserting \eqref{Zspace} yields
\[
             \mathcal N\le C(\delta+\cA)+C\zeta\mathcal N .
\]
Decreasing $\zeta$ proves the assertion.
\end{proof}

\section{The uniform variation estimate}\label{close}

\begin{proof}[Proof of the variation bound in Theorem~\ref{main}]
Choose the analytic disk and the bounds in Proposition~\ref{scalar}
from the frozen matrices. Choose $\eta$ small for that proposition
and Proposition~\ref{intprop}, including separation of the flux
intervals. Next choose the cutoff in Section~\ref{lift}
and the compensating coefficient in Lemma~\ref{highlemma}. Choose the weight scale $\alpha\le\alpha_0$
small for all the weighted estimates, where $\alpha_0$ is fixed
in the proof of Proposition~\ref{scalar}. The remaining smallness requirements are on
$\zeta=K\delta$, including \eqref{hsmall}. No constant obtained
in this order of choices depends on the observation time.

The amplitudes in \eqref{amplitude} are continuous into
$L^1_x$ by the construction of $W$ and smoothness of the frame.
Their spatial coefficients satisfy \eqref{hsmall} by \eqref{signh}.
On a finite strip the sources are integrable by the regularity
of $W$ and \eqref{vtime}, \eqref{scalartrans}, \eqref{graphform}.
Thus all the hypotheses of Proposition~\ref{intprop} hold.
The initial tensor of \eqref{twopoint} may be nonzero.
Its $L^1(\R^2)$ norm is bounded by
$2\eta\|w_i(0)\|_1^2$, precisely the initial contribution allowed
in \eqref{plane}.

By \eqref{amplitude} and \eqref{smallW}, $M\le C\zeta$. Also
$D_\eta\le C\mathcal N$ and the initial mass of the
scalar sequences is bounded by $C\delta$. Hence Propositions
\ref{sources} and~\ref{intprop} give
\[
     M\le C\mathcal N,\qquad
     \cA\le CM(M+\mathcal N)\le C\zeta\mathcal N,\qquad
     \mathcal N\le C(\delta+\cA).
\]
Absorb the last occurrence of $\mathcal N$ after substitution.
It follows that
\begin{equation}\label{finalerror}
            M+\mathcal N\le C\delta,\qquad \cA\le C\delta^2 .
\end{equation}
Finally $JW=q$ and \eqref{graphform} imply
\[
 \sup_{t\le T}\|q(t)\|_1
     \le C\left(M+\sup_{t\le T}\sum_i\|Y_i(t)\|_1\right)
     \le C_*\delta .
\]
The supremum is bounded by the sum of the time-interval suprema
in $[Y]$. Fix $K>2\max(1,C_*)$, then decrease $\delta_0$ so that
all requirements on $K\delta_0$ hold. The strict improvement of
\eqref{trial}, Proposition~\ref{regular} and the continuation
result of Section~\ref{local} give a global solution and prove
\eqref{tv}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{waveprop}]
By the scaling in Section~\ref{outline} it suffices to take $\nu=1$.
Equations \eqref{rec}, \eqref{scalartrans} and \eqref{graphform}
give \textup{(i)}. The error norms in \eqref{Ndef} dominate the
space-time integrals in \eqref{waveerrors}, so \eqref{finalerror}
gives \textup{(ii)} and \textup{(iv)}. Integrating \eqref{correct}
for each amplitude and using \eqref{finalerror} gives \textup{(iii)}.
\end{proof}

The construction is consistent under restriction to a shorter strip.
The construction \eqref{eW} is unique on each strip, and in \eqref{directions} the
spatial inverse acts at a fixed time while the transport inverse
uses only earlier times. Thus the same contraction gives the
restricted direction. The bounds therefore hold also on the entire
half-line in time by monotone convergence.

The proof permits a zero characteristic speed and arbitrary
multiplicities in the compression to $\ker B_*$. The only use of
the relative size of the moment radius in the last step was to
choose it first. While \eqref{tracegoal} yields a bound uniform in
small $\eta$ after estimating the initial tensor, the norm
of the frozen resolvent $\cR_z$ on the circles is $1/\eta$ and
the cutoff in \eqref{skcut} also depends on $\eta$.

\section{Existence and continuation on smooth strips}\label{local}

The differentiations in the proof require justification.
There are two distinct issues. The evolution with positive
regularization must exist until its low norms reach a prescribed
bound. The time on which those bounds persist must be independent
of the positive regularization.

\begin{proposition}\label{exist}
Under \textup{(H1)--(H3)}, let the initial data take values in
a compact subset of the coefficient neighborhood and have the
smoothness and integrability of Theorem~\ref{main}. Without any
smallness or preparation, there is a unique local smooth solution with
$q\in C_tX^4$. It preserves the end states and can be continued
as long as its values stay in a compact subset of the coefficient
neighborhood and $\|q\|_{X^4}$ stays bounded.

On each such finite strip let $v(0)\in X^k$ and $a\in C_tX^k$
for every $k$. With coefficients prescribed by $u$, each of
$Ev=a$ and $E_{\rm h}v=a$ has a unique solution in $C^1_tX^k$
for every $k$.
\end{proposition}

\begin{proof}
In this section constants may depend
on the compact state set and on a fixed bound for $\|q\|_{H^4}$.
They need not be small.

\subsection*{A local solution with positive regularization}
Replace $B$ by $B+\mu I$, $0<\mu\le1$. For fixed $\mu$, let $\bar u$
be the initial state at the beginning of a time interval. First
solve for $v=u-\bar u$ with zero initial data in
\[
            \mathcal P=C([0,t];H^4)\cap L^2(0,t;H^5).
\]
The lifespan must depend only on $\mu$, the state set and
$\|\bar u_x\|_{H^4}$, even if higher derivatives of $\bar u$
are large. This will allow a restart on the basis of an estimate
uniform in $\mu$.

Freeze the principal matrix at $\bar u$. For $t\le1$ the
zero-data inverse of
$\partial_t-(B(\bar u)+\mu I)\partial_{xx}$ maps $L^2_t H^3$
to $\mathcal P$. To construct it for smooth coefficients, conjugate
by $S(\bar u)^{1/2}$ so the principal matrix is symmetric positive
definite. Project in $x$ onto bounded frequency intervals.
Testing derivatives through order four, with the top derivative
of the forcing integrated once by parts, gives a bound in
$\mathcal P$ and a bound for the time derivative in $L^2_tH^3$.
The projections disappear from the pairings by orthogonality.
Weak compactness gives existence, the energy gives uniqueness
and the Hilbert space energy identity gives continuity in $H^4$.

To see the stated dependence, repeat the estimate on the smooth
linear solution in its original coordinates, testing the equation
at order $l$ against $S(\bar u)\partial_x^l v$. Terms from the
leading coefficient contain
\[
  \partial_x^j B(\bar u)\,\partial_x^{l+2-j}v,
               \qquad 1\le j\le l\le4 .
\]
The first factor is bounded in supremum by the assumed slope
bound. The second has at most five derivatives, and strict
ellipticity absorbs the top one. The integration by parts on
the forcing uses only one derivative of $S(\bar u)$. Approximation
now gives the desired bound for the inverse.

Apply this inverse to the remaining terms of the equation. On
a ball of radius $r$ in $\mathcal P$ the term
\[
             \big(B(\bar u+v)-B(\bar u)\big)v_{xx}
\]
has Lipschitz constant $Cr$ in $L^2_tH^3$ by the algebra
property of $H^3$ and the smooth composition estimate.
All other terms have size and Lipschitz constant at most
$C\sqrt t$ there. In particular $\bar u_{xx}$ belongs to $H^3$
by the same slope bound. Choosing $r$ first and then $t$ gives
a contraction with the asserted lifespan.

\subsection*{Smoothness on the same interval}
The contraction gives $q\in C_tH^3\cap L^2_tH^4$. It remains to verify
that gaining a derivative does not shorten the interval.
Suppose $q\in C_tH^{k-1}\cap L^2_tH^k$ for $k\ge4$. For a
translation $\tau_h$ write $D_h=(\tau_h-I)/h$ and put
$w=D_h\partial_x^{k-1}q$. Applying this operator to the slope
equation in divergence form gives
\[
      w_t=\partial_x\big((\tau_h B+\mu I)w_x+b_h\big),\qquad
                   \|b_h\|_{L^2_tL^2_x}\le C_k
\]
uniformly as $h\to0$, with constants allowed to depend on $\mu$.
Indeed $(D_h B)\partial_x^k q$ has this bound. The products
$(\partial_x^j B)\partial_x^{k-j}q$ with $1\le j\le k-1$
are in $L^2_tH^1$ before the difference quotient, and
$-Aq+\theta DB[q]q$ is in $L^2_tH^k$.

For fixed $h$, $w\in L^2_tH^1$ and $w_t\in L^2_tH^{-1}$,
so it is legitimate to test against $(\tau_h S)w$. Both $S_x$ and $S_t$ are bounded
by the inductive hypothesis and \eqref{pde} with the added
viscosity. Strict ellipticity and the $H^k$ initial slope bound
give a uniform bound for $w$ in $L^\infty_tL^2\cap L^2_tH^1$.
Passing to the limit gives $q\in L^2_tH^{k+1}$, hence
$q_t\in L^2_tH^{k-1}$ by the equation and $q\in C_tH^k$ by
the energy identity. This proves smoothness on the interval
of the original contraction.

\subsection*{Estimates independent of the regularization}
Use the symmetric calculation of Proposition~\ref{regular} without
the compensating term. With $\|q^\mu\|_{H^4}\le R_0$ the product
bounds hold with $C_{R_0}$ in place of a small factor. Terms
involving the extra diffusion $\mu I$ give positive dissipation
$\mu\|\rho_j\partial_x^{l+1}q^\mu\|_2^2$ up to a constant factor
and lower terms. For $0\le t\le1$ this gives
\begin{equation}\label{restart}
 N_j(q^\mu(t),4)\le C e^{C_{R_0}t}N_j(q(0),4)
\end{equation}
and the analogous estimate with weight one. Take $R_0$ larger
than twice the initial bound including the equivalence constant.
Shortening the interval improves the provisional bound. Also
$\|u^\mu_t\|_{H^3}\le C_{R_0}$ keeps the values in the neighborhood
and controls the $L^2$ norm of $u^\mu-\bar u$. For fixed $\mu$ the
restart argument thus reaches this common interval.

At order $k>4$ retain the terms of \eqref{product} containing
$q^\mu_{k+1}$ and $q^\mu_{k+2}$. Among the other slope factors
the second largest order is at most
$\lfloor(k+1)/2\rfloor\le k-2$. Hence an $H^{k-1}$ bound controls
all but one factor in supremum. The weighted estimate at order $k$
is linear in the order $k$ energy, with a coefficient bounded in
terms of the preceding order. Induction gives every smooth norm
on the common interval. The corresponding weighted estimates are
summable over cells since the initial slope belongs to every $X^k$.

\subsection*{Passage to the limit}
Consider two parameters $\mu$ and $\widetilde\mu$.
Set $v=u^\mu-u^{\widetilde\mu}$ and use principal coefficients
at $u^\mu$ in the difference equation. This gives
\[
 \|(B(u^\mu)-B(u^{\widetilde\mu}))u^{\widetilde\mu}_{xx}\|_{H^3}
 \le C_{R_0}\|v\|_{H^3}.
\]
The regularizing difference costs $C_{R_0}|\mu-\widetilde\mu|$
in the same norm. In divergence form
expand $DB[q]q$ by subtracting one factor at a time. Both coefficients
of $v_x$ in this difference take values in the fixed range.
At top order integrate by parts as in \eqref{move}. The other
differentiated terms are controlled by the $H^4$ bounds on the
two slopes. The symmetric difference estimate gives
\[
 \sup_{s\le t}\|v(s)\|_{H^3}
 \le C_{R_0,t}\big(\|v(0)\|_{H^3}+|\mu-\widetilde\mu|\big).
\]
For identical initial data, interpolation with the higher estimates
yields smooth convergence. The same estimate at zero regularization
gives uniqueness. Since $u(t)-\bar u\in H^3$, both end states
persist. The summable cell majorant in \eqref{restart} implies
continuity in $X^4$, first on finitely many cells and then on the
line. In particular the variation is continuous. Repeating the
argument at later slices gives the continuation assertion.

\subsection*{Prescribed coefficients}
For $E$ and $E_{\rm h}$ add $-\mu\partial_{xx}$ to the
left hand side. For fixed $\mu>0$ the linear construction above
applies on short intervals by freezing the smooth second order
coefficient at the left endpoint in time. Its change is small in
the multiplier norm on a short interval. All other terms have at
most one derivative after using \eqref{Bsplit} on the convolution
in $E_{\rm h}$. The construction applies to Hilbert space valued
columns by finite dimensional approximation.

On a compact time interval the calculation of \eqref{linear} at
any order $k$ gives for either equation
\[
 I_{j,k}'+cD_j(v,k)^2+c\mu N_j(v_x,k)^2
 \le C I_{j,k}+C\sqrt{I_{j,k}}\,N_j(a,k).
\]
Here $C$ may depend on the higher coefficient bounds on the
strip. Indeed the only additional derivative from the prescribed
coefficients is a multiple of $B_x\partial_x^{l+1}v$ at order
$l$. Split it by \eqref{proj} and use \eqref{move} on its kernel
part. The convolution is bounded by $C N_j(v,0)$ by the weight
ratio estimate of Lemma~\ref{highlemma}, without requiring smallness.
The scalar regularization contributes weight and symmetrizer
derivatives bounded by half its dissipation plus $C I_{j,k}$.
For high data and forcing the regularized $E_{\rm h}$ equation
preserves the Fourier hole since the added term has constant
coefficients. In the difference of two regularizations the
additional forcing is
$(\mu-\widetilde\mu)\partial_{xx}v^{\widetilde\mu}$, bounded at
the required order by using two higher derivatives. Summing the
weighted estimates proves convergence in $C_tX^k$ and uniqueness.
\end{proof}

The range condition has two distinct uses. It puts
$DB[v_x]q$ in a space where \eqref{move} applies and it keeps
the differentiated error of \eqref{comm} in the same range.
The identity $DB[k]Q=-B\,DQ[k]$ alone controls the kernel in
the second argument of $DB[k]v$. It gives no corresponding
conclusion for the first argument. This is the reason for the
distinction between the two forms of viscosity in (H3).

\section{Stability of the viscous flow}\label{stability}

It remains to prove \eqref{preparedflow}. A translation of a solution has
infinitesimal displacement $q=u_x$. Thus the linearized equation
has at least one solution whose mass is already controlled.
For a general perturbation $h$ the issue is to estimate its
interaction with $q$. Even within a single family there are two
different cancellations. One comes from interchanging $q$ and
$h$ in the linearized equation. The other comes from the difference
of speeds in the commutator. The argument uses a separate tensor for
each cancellation.

\subsection{The linearized equation}
Let $u$ be a solution on $[0,T]$ with prepared data. By
the variation bound \eqref{tv} and the estimates in Section~\ref{close},
\eqref{regbound}, \eqref{smallW} and \eqref{finalerror} hold with
fixed multiples of $\delta$ in the bounds of first order.
The radius $\eta$ and all subsequent parameters are fixed as in
Section~\ref{close}. The claim is that
\begin{equation}\label{perturb}
              \sup_{t\le T}\|h(t)\|_1\le C\|h(0)\|_{X^1},
\end{equation}
with $C$ independent of $T$. First take $h(0)$ smooth with
integrable derivatives of all orders, including order zero.

With the operator $E$ of \eqref{HE}, differentiation of \eqref{pde}
gives
\begin{equation}\label{linearsource}
 \begin{split}
 Eh={}&DA[q]h-DA[h]q\\
 &+(1-\theta)\big(DB[h]q_x-DB[q]h_x\big)\\
 &+\theta\partial_x\big(DB[h]q-DB[q]h\big).
 \end{split}
\end{equation}
Indeed moving the transport into divergence form contributes
$DA[q]h$. For $\theta=1$ the linearization of the viscous flux
is $Bh_x+DB[h]q$, whereas $Hh$ contains $-Bh_x-DB[q]h$.
Every difference on the right vanishes when $h$ is a constant
multiple of $q$.

The following regularity justifies this calculation for
derivatives of the flow. In the equation for $h_t$ the only terms
with derivatives of $h$ besides $-Ah_x+Bh_{xx}$ are
\[
                   \theta\big(DB[q]h_x+DB[h_x]q\big).
\]
Their images lie in the range of $B$ by (H3). At order $l$ the
terms with $\partial_x^{l+1}h$ arising here admit the integration
by parts \eqref{move}. Those coming from differentiating $B$
in $Bh_{xx}$ use \eqref{proj} as in \eqref{symen}. All lower
terms are bounded in weighted energy by smooth coefficient norms
on the strip. Hence the construction for prescribed coefficients
in Section~\ref{local} applies. In particular at any fixed order
$k$ the norms $N_j(h(t),k)$ are bounded by $C_{k,T}N_j(h(0),k)$,
with constants that can depend on higher derivatives of $u$.

For two solutions along a smooth segment of data the same
calculation applies to their difference. Take the principal
coefficients at the first state and write differences of matrix
functions as averaged derivatives applied to the state difference.
The top first-order terms from the quadratic viscosity still have
image in the fixed range. The higher bounds from
Section~\ref{local} are uniform on the segment for each fixed
strip. Summing in $j$ therefore bounds the difference quotients
in $C_tX^{k+2}$ if the initial tangent belongs to $X^{k+2}$.
Subtract the linearized solution from a quotient. At order $k$
the Taylor remainders tend to zero in $C_tX^k$, since each is a
product of a difference tending to zero and a bounded quotient,
with at most two additional derivatives. The forced energy estimate
at order $k$ proves differentiability, in particular in $L^1$.
The next step is the uniform bound \eqref{perturb}.

\subsection{Separating a differentiated source}
The last line of \eqref{linearsource} has an outside derivative.
If it enters the moment equation, the profile
error equation will differentiate it once more. Instead set
\begin{equation}\label{splitpert}
       (E+1)z=Eh,\qquad z(0)=0,\qquad k=h-z,\qquad Ek=z .
\end{equation}
Use the damping for $z$ and construct moments only for $k$.
If $Eh=a+\partial_x d$ with $\Pd d=d$, then
\begin{equation}\label{zdamp}
      [z]+\|\Pd z_x\|_{L^1_tX}\le C\big(\|a\|_{L^1_tX}+[d]\big).
\end{equation}
This is the last assertion following Lemma~\ref{highlemma}.
In particular there is no need to estimate $Qz_x$.

Apply \eqref{eW} with input $p=k$ and $b=z$, using a separate
complex parameter on the circles. Denote the resulting sequence
of moments by $V$. Proposition~\ref{moments} gives
\[
 JV=k,\qquad f^k=(H-P)V,\qquad g^k=EV,\qquad
 \|V(0)\|_{X^1}+\|f^k(0)\|_X\le C\|h(0)\|_{X^1}.
\]
In the error estimate \eqref{damping} the quantities are now
\begin{equation}\label{pertprofile}
 G=g^k-\iota z,\qquad C_V=[E,H]V+(H-A_*)\iota z .
\end{equation}
The extra term has the form
\[
   (A-A_*+(1-\theta) B_x)\iota z-\partial_x(B\iota z).
\]
It costs at most $C[z]$ in \eqref{damping}, since the last flux
takes values in the range even when the projections in $\iota$ do
not preserve that range. Also $\|\iota z\|_{L^1_tX}\le C[z]$.
This is why a bound on the derivative of the full $z$ is unnecessary.

Use superscripts $q,k$ for the errors of $W,V$ respectively.
Write $w_i$ for the amplitude of $W_i$ and $v_i$ for that of $V_i$.
In Proposition~\ref{scalar} the equations \eqref{directions}
for the direction involve only the base solution. Both decompositions therefore use
the \emph{same} $R_i,h_i$. In particular
\[
   V_i=R_i(F)v_i+Y_i^k,\qquad
   v_{i,x}=h_i(F)v_i+e_i^k,\qquad v_{i,t}+P_i v_{i,x}=s_i^k .
\]
Let $\ell^k$ denote the right hand side of \eqref{vtime} for $V$.
Set
\begin{equation}\label{pertcost}
 \begin{split}
 b_0&=\|h(0)\|_{X^1},\qquad M_k=\sup_{t\le T}\sum_i\|v_i(t)\|_1,\\
 N_k&=b_0+[f^k]+[Y^k]+[e^k]
                +\|(\Pd f^k_x,g^k,\ell^k,s^k)\|_{L^1_tX},\\
 D&=M_k+N_k+[z]+\|\Pd z_x\|_{L^1_tX}.
 \end{split}
\end{equation}
All these quantities are finite by the estimates on a smooth strip.
The corresponding $M_q,N_q$ for $W$ are $M,\mathcal N$ in
\eqref{finalerror}. In particular $M_q+N_q\le C\delta$.
The pointwise bounds are
\[
       |w|+|Y^q|\le C\delta,\qquad |v|\le CD.
\]
The first follows from \eqref{smallW}. For the second,
$\|v_{i,x}(t)\|_1\le C\|v_i(t)\|_1+\|e_i^k(t)\|_1$ suffices by
integration in space.

\subsection{The two mixed tensors}
Let $Z$ now denote the collection
\[
 \begin{array}{ll}
 w_i\otimes v_j & (i\ne j),\\[2pt]
 w_i\otimes v_i-v_i\otimes w_i,\qquad
 w_i\otimes Fv_i-Fw_i\otimes v_i & (1\le i\le n).
 \end{array}
\]
The required estimate is
\begin{equation}\label{mixedcost}
           \iint|Z|+\|(Z,Z_x)\|_{L^1_tX}\le C_\eta\delta D .
\end{equation}
For different families apply the ordered integral in \eqref{cross}
to one mass of each kind. The initial cost and the terms from the
two sources are bounded in sum by
\[
                 C(M_q M_k+M_q N_k+M_k N_q)\le C\delta D .
\]
For equal families suppress $i$ and put
\[
 U=w(t,x)\otimes v(t,y),\quad
 U'=v(t,x)\otimes w(t,y),\quad D_F=I\otimes F-F\otimes I.
\]
On $x=y$ the two tensors
\[
                         U-U',\qquad D_F(U+U')
\]
are skew. They satisfy \eqref{Zequations} because the two amplitudes
use the same function $h_i$ and $D_F$ commutes with both shifts.
For $U-U'$ the sum of the initial $L^1(\R^2)$ norm and the
integrated source cost on the left of \eqref{tensorcost} is bounded
by $C\delta D$. Indeed replacing one factor with a source leaves
the spatial integral of the other bounded by its mass. For
$D_F(U+U')$ the bound gains a factor $2\eta$. The argument
from \eqref{plane} through \eqref{commtrace} uses only these
equations and skewness on the diagonal. It bounds the diagonal
integral by $C/\eta$ times the sum just estimated. This controls
the first mixed tensor of the family. For the second use
\[
                    2D_FU=D_F(U+U')+D_F(U-U').
\]
Here the antisymmetric part $U-U'$ was estimated before applying
the speed difference. This proves the integral bound for $Z$.

On the diagonal the spatial equations give
\[
          |Z_x|\le C|Z|+C\delta |e^k|+CD|e^q|.
\]
Indeed for the two products in a single family the principal
operator is $h_i(F)\otimes I+I\otimes h_i(F)$ in both cases.
Integrate this inequality and use the cellwise $W^{1,1}$ estimate
of \eqref{Zspace} to control $\|Z\|_{L^1_tX}$. Then the same
inequality controls $\|Z_x\|_{L^1_tX}$. This proves
\eqref{mixedcost}. In particular, if a leading flux is a linear
image of $Z$ with bounded coefficient and bounded spatial derivative
of the coefficient, its derivative costs at most $C_\eta\delta D$
in $L^1_tX$.

\subsection{The source for the damped part}
Write $T_i a=(R_i(F)a)_0$ and put
\[
   q^0=\sum_i T_i w_i,\quad k^0=\sum_i T_i v_i,\qquad
   q=q^0+JY^q,\quad h=k^0+JY^k+z .
\]
The right hand side of \eqref{linearsource} splits
as in \eqref{zdamp} with
\begin{equation}\label{pertforce}
             \|a\|_{L^1_tX}+[d]\le C_\eta\delta D.
\end{equation}
In an alternating bilinear expression in $q,h$, first replace $h$
by $k^0$, using $|q|\le C\delta$, and then $q$ by $q^0$, using
$|k^0|\le CD$. The error is bounded by
\[
                  C\big(D|Y^q|+\delta(|Y^k|+|z|)\big).
\]
This bound costs at most $C\delta D$ even in the norm \eqref{slabs}.
The leading expression is a bounded linear image of $Z$. Indeed
when the indices coincide both inputs use the same $T_i$, so that
the difference acts on $w_i\otimes v_i-v_i\otimes w_i$. All
contractions here are bounded on the Hilbert tensor product as in
\eqref{tensor}. This treats the first line of \eqref{linearsource}.
For $\theta=1$ use the same expansion inside the flux. Differentiate
the leading image of $Z$ by \eqref{mixedcost}, since $T_i$ and
$T_{i,x}$ are bounded. The remaining flux is range-valued by (H3).

For $\theta=0$ the argument must also compare spatial derivatives. Define
the operator on scalar sequences
\[
  K_i a=\Big[\big(B^\#(A-P_i)R_i+Q(R_{i,x}+R_i h_i)\big)a\Big]_0 ,
\]
where analytic coefficients are evaluated at $F$ and the subscript
zero selects the zeroth column. Split the derivative into the
range and kernel projections as in the proof of \eqref{commbound}.
This gives
\begin{equation}\label{commonK}
 \begin{split}
 q_x&=\sum_i K_i w_i+O(|Y^q|+|f^q|+|e^q|)+QJY^q_x,\\
 k_x&=\sum_i K_i v_i+O(|Y^k|+|f^k|+|e^k|)+QJY^k_x .
 \end{split}
\end{equation}
In $DB[h]q_x$ replace $h$ by $k^0$ before using \eqref{commonK}.
This costs $C\delta(|Y^k|+|z|)$ by the actual bound for $q_x$.
In $DB[q]h_x$ first separate the derivative errors using the full
$q$. The ordinary errors in \eqref{commonK} now have multipliers
bounded by $CD$ and $C\delta$ respectively. The term
$DB[q]\Pd z_x$ costs $C\delta|\Pd z_x|$. In the principal term
replacing $q$ by $q^0$ costs $CD|Y^q|$. The resulting leading
difference is again an image of $Z$. In a single family apply
$a\otimes b\mapsto DB[T_i a]K_i b$ to
$v_i\otimes w_i-w_i\otimes v_i$.

The kernel derivatives left over are
\[
             DB[k^0]QJY^q_x-DB[q]Q(JY^k_x+z_x).
\]
For each product $G p_x$ write $\partial_x(Gp)-G_xp$.
The fluxes are range-valued by \eqref{proj}, and their norms
in \eqref{slabs} cost at most $C\delta D$. Since
$|k^0_x|\le C(D+|e^k|)$ and $|Y^q|\le C\delta$, the ordinary
terms cost pointwise at most
\[
           C\big(D|Y^q|+\delta |e^k|+\delta(|Y^k|+|z|)\big).
\]
This proves \eqref{pertforce} without estimating $h_x$ in supremum.
It follows from \eqref{zdamp} that
\begin{equation}\label{zsmall}
                   [z]+\|\Pd z_x\|_{L^1_tX}\le C_\eta\delta D .
\end{equation}

\subsection{The profile error and reconstruction}
The identity \eqref{comm} holds with $V,f^k$ in place of $W,f$,
since its derivation uses only $HV=PV+f^k$. For any sequence of
columns $p_i=L_i(F)v_i+b_i$ with uniformly bounded analytic
coefficients the mixed version of \eqref{rule} reads
\begin{equation}\label{mixedrule}
     |\cD_G(p)|\le C\big(|Z|+D(|Y^q|+|f^q|)+\delta|b|\big).
\end{equation}
Indeed use $m=JP(Rw)+O(|Y^q|+|f^q|)$ and $q=q^0+JY^q$.
The leading part acts as in \eqref{tensor} on $w_j\otimes v_i$.
When $i=j$ the speed difference produces the second mixed tensor
up to sign. This is where the estimate of $D_FU$ enters.

Apply \eqref{mixedrule} to $\cD_A(V)$, and for $\theta=1$ also
to $\cD_B(V)$ inside the differentiated flux. As before the leading
flux has derivative bounded in $L^1_tX$ by \eqref{mixedcost}.
The flux error, including $-DB[q]f^k$, takes values in the range
and costs at most $C\delta D$ in \eqref{slabs}. For $\theta=0$
apply \eqref{mixedrule} to $V_x$ after the splitting in
\eqref{commonK}, before taking zeroth entries. The term $QY_x^k$
is treated separately. Its coefficients $DB[m]Q$ and $-DB[q]QP$,
and the coefficient $-DB[q]Q$ of $f_x^k$, have image in the range.
Their norms and first spatial derivatives are bounded by $C\delta$
by \eqref{regbound}. Moving these derivatives onto fluxes as above
costs $C\delta([Y^k]+[f^k])$. The remaining derivative costs
$C\delta\|\Pd f_x^k\|_{L^1_tX}$.

It follows from \eqref{pertprofile} and \eqref{damping} that
\[
     [f^k]+\|(\Pd f^k_x,g^k)\|_{L^1_tX}
                   \le C_\eta\big(b_0+[z]+\delta D\big).
\]
In \eqref{vtime} the two frame derivatives combine as in \eqref{ell}
and satisfy \eqref{mixedrule} with $L_i(F)=U^{-1}R_i(F)$.
Here $U$ is the frame of Section~\ref{graph}. Using the integral
estimate for $g^k$ just obtained and \eqref{scalartrans} gives
the same bound for $\|(\ell^k,s^k)\|_{L^1_tX}$. By \eqref{graphbound}
it holds also for $[Y^k]+[e^k]$. Finally \eqref{intbound} gives
$M_k\le C N_k$. Inserting \eqref{zsmall} into \eqref{pertcost}
therefore yields
\[
                         D\le C_\eta(b_0+\delta D).
\]
Choose $\delta$ small and absorb the last term. The identity
$h=JV+z$ and the representation of $V_i$ now prove
\eqref{perturb}.

\subsection{Dependence on the initial data}
For prepared data $a,b$ with integrable difference, the segment
joining them satisfies \eqref{prep}, and $a-b\in X^1$ by
\eqref{cellcomparison}. Integrating \eqref{perturb} along the
segment gives \eqref{preparedflow} at $\nu=1$. The dilation of
Section~\ref{outline} now completes the proof of Theorem~\ref{main}.

\section{Comparison and passage to the limit}\label{scaling}

Return to \eqref{pde} with $\nu>0$. In
Sections~\ref{scaling}--\ref{entropyproof}, preparation of data in
the physical variable $x$ always refers to the scale $\nu$.
This section first derives a comparison estimate from \eqref{preparedflow}
and then outlines the proof of Corollary~\ref{limit}.

\subsection{Comparison with a smooth curve}
Let $U(t)$ be a smooth curve of data prepared at scale
$\nu$ with fixed end states on $[0,T]$. Assume its positive spatial derivatives are continuous
in $X^k$ at every required order and $U_t$ is continuous in the
space $X_\nu^1$. Write
\[
 \mathcal E^\nu U=U_t+A(U)U_x
                 -\nu\big(B(U)U_{xx}+\theta DB(U)[U_x]U_x\big).
\]
Then
\begin{equation}\label{forced}
 \|S_T^\nu U(0)-U(T)\|_1
               \le C\int_0^T\|\mathcal E^\nu U(t)\|_{X_\nu^1}\dd t .
\end{equation}
Indeed consider $t\mapsto S_{T-t}^\nu U(t)$. To compare its
values at $t,t+r$, apply \eqref{preparedflow}
to $S_r^\nu U(t)$ and $U(t+r)$. The short restart costs only
a fixed enlargement of the preparation bound by \eqref{regbound}.
By Section~\ref{local} and the equation, at fixed viscosity
\[
        \frac{U(t+r)-S_r^\nu U(t)}{r}
        \longrightarrow \mathcal E^\nu U(t)
                  \quad\text{in }X_\nu^1 .
\]
For continuity from the left, \eqref{regbound} and the equation give
$\|S_r^\nu U(s)-U(s)\|_{X_\nu^1}\le C_\nu r$
uniformly in $s$. Apply \eqref{preparedflow} from $s=t-r$ and
use continuity of the curve in the same norm. Integrate the
resulting upper right derivative bound for the distance from the
initial value of the curve to obtain \eqref{forced}. Using the
last bound of \eqref{cellcomparison} at every subdivision would
accumulate a fixed error at each step.

\subsection{From a layer to a solution}
As explained in Section~\ref{speedsketch}, the two norm balances
lead to the jump condition \eqref{admissible}. Fix a layer $U_j$
in that condition. At any viscosity, $U_j((x-st)/\nu)$
has residual of $X_\nu^1$ norm at most
$2\|\mathcal P_s(U_j)\|_{X^1}$, which tends to zero by
interpolation. First send $\nu$ to zero with $j$ fixed, then
send $j$ to infinity. Every subsequential flow must propagate
this step at speed $s$. On an interval of variation $V$ the
same comparison with the frozen linear solution gives an error
at most $CtV^2$ away from the endpoints. Subdividing a time
slice makes the sum of these errors arbitrarily small compared
with $t$, while the step comparison treats the endpoints.
This yields uniqueness in Section~\ref{limitproof}.

Finally suppose $A=Df$ and the diffusion is in divergence form.
Integration along a layer starting at $a$ gives
$f(U_j)-f(a)-s(U_j-a)=B(U_j)U_j'+o(1)$.
The paths extracted from the solution have an additional property.
With $r$ the frozen eigenvector oriented toward the right state
and $z=r\trp(U_j-a)$, they satisfy
\[
 |(I-rr\trp)U_j'|\le c_1|z'|+E_j,\qquad \|E_j\|_1\to0 ,
\]
where $c_1$ is small. Solving the transverse flux equations leaves
a scalar flux with the sign of the intermediate Hugoniot speed
minus $s$. In the projected equation the coefficient of $z'$ is
close to $\beta_i>0$. On a closed interval of strictly negative
scalar flux the displayed bound forces $(z')_+\le CE_j$ for large
$j$. The path could never cross that interval from left to right.
Thus every intermediate speed is at least $s$, which is Liu's
condition (Section~\ref{entropyproof}).

\section{Compactness and admissibility of jumps}\label{jumpsection}

At a jump of speed $s$ the derivative of the limit in the
direction $(1,s)$ has no mass on the jump curve. To extract a
layer, it is necessary to control the \emph{absolute value} of
$u^\nu_t+s u^\nu_x$ before passing to the limit. The norm balance
of Section~\ref{diss}, applied to two different sequences, will
give precisely this control.

\subsection{Estimates in physical variables}
Let $u^\nu=S_t^\nu u_0^\nu$ and put $q=u^\nu_x$,
$m=-u^\nu_t$. The estimate \eqref{regbound} in viscosity units
and the equation give, for prepared solutions,
\begin{equation}\label{jumpcompact}
 \|q(t)\|_1+\nu\|q_x(t)\|_1+\nu\|q(t)\|_\infty+\|m(t)\|_1
 \le C\delta .
\end{equation}
Integrating the bound for $m$ gives
\begin{equation}\label{timemod}
 \|u^\nu(t)-u^\nu(t')\|_1\le C\delta|t-t'|,\qquad t,t'\ge0 .
\end{equation}
The estimate concerns differences, so the two endstates may differ.
The spatial BV bound and \eqref{timemod} give compactness in
$C([0,T];L^1_{\rm loc})$ for each finite $T$. Every limit $u$ has
trace $u_0$ and is Lipschitz in time in the $L^1$ distance, by
exhaustion in space. In particular $u$ belongs to $BV_{\rm loc}$
in space-time.

Apply the decomposition \eqref{skgraph} and the bounds
\eqref{waveerrors} on $(0,T)\times\R$. In particular the profile
error $f$ and the remainder $Y$ tend to zero in space-time $L^1$
as $\nu\downarrow0$.
The radius $\eta$ is fixed. Recall that $P_i=\lambda_i+F$,
$F=\eta L$ and $L$ is the backward shift. In particular $R_i(F)$
commutes with this shift, acting on scalar sequences on one side
and vector sequences on the other. By \eqref{signh} and the series
for $R_i(F)$,
\[
                 \|R_i(F)-r_i\|\le C\eta+C_\eta\delta .
\]
The analytic disk and its bound are fixed before $\eta$ is chosen.
In particular the coefficient of $\eta$ is uniform, whereas the
bound for $\zeta=K\delta$ in \eqref{signh} can depend on $\eta$.

\subsection{Two norm balances on a jump curve}
For one family temporarily omit $i$. Set
\[
 \rho=|w|,\quad n=w/\rho,\quad \alpha=\ip{n}{Ln},\quad
 d_L=|(L-\alpha)n|,\quad c=\lambda+\eta\alpha ,
\]
with $n=0$ at $\rho=0$. By \eqref{ordinary}, the divergence of the
current $\rho(1,c)$ is a measure of uniformly bounded total
variation. Indeed, the positive part is bounded by the integrated
sources and the negative part by the same quantity plus the
initial mass, by spatial exhaustion. Integrating \eqref{correct},
whose dissipation coefficient in physical variables is a positive
constant times $\eta^2/\nu$, gives
\begin{equation}\label{jumpdiss}
 \iint \rho\big(d_L^2+(|\alpha|-1/2)_+^2\big)
           \le C_\eta\nu\delta .
\end{equation}

The second sequence is $\widehat w=(2I+L)w$. It solves the same
two equations with sources $(2I+L)s_i,(2I+L)e_i$. Its norm current
therefore has the same divergence bound. Since
\[
 \widehat w=(2+\alpha)w+\rho(L-\alpha)n,\qquad 2+\alpha\ge1 ,
\]
this current differs from $(2+\alpha)\rho(1,c)$ by at most
$C\rho d_L$, using the Lipschitz continuity and positive
homogeneity of the norm and flux. By \eqref{jumpdiss} and
Cauchy--Schwarz the difference tends to zero locally in $L^1$.

Pass to a further subsequence so that, for each family,
\[
 (\rho,\rho c,\rho c^2)\dd t\dd x
 \ \stackrel{*}{\rightharpoonup}\ (\mu_0,\mu_1,\mu_2)
\]
locally as measures on $0<t<T$. The currents
$(\mu_0,\mu_1)$ and $(\mu_1,\mu_2)$ both have measure divergence.
Indeed, the second is the limit of $\eta$ times the current of
$\widehat w$ plus $(\lambda-2\eta)$ times that of $w$.
The time marginal of each $\mu_0$ is bounded by $C\delta\dd t$.
Restoring the family index, \eqref{skgraph} and \eqref{waveerrors} yield
\[
          |D_tu|+|D_xu|\le C\sum_i\mu_{i,0}.
\]

A vector measure with measure divergence is tangent to a $C^1$
graph $\Gamma=\{x=\gamma(t)\}$ on its restriction to the graph.
In fact, test the divergence with
\[
   (x-\gamma(t))\,\chi\big((x-\gamma(t))/r\big)\,\phi(t,x),
\]
where $\chi,\phi$ are smooth with compact support and $\chi(0)=1$.
These $C^1$ tests are allowed by approximation. They tend uniformly
to zero and their gradients converge boundedly to
$\mathbf 1_\Gamma\phi(-\gamma',1)$. Applied to the two currents
this gives, on $\Gamma$,
\begin{equation}\label{jumptangent}
             \mu_1=\gamma'\mu_0,\qquad
             \mu_2=\gamma'\mu_1=(\gamma')^2\mu_0.
\end{equation}
Thus a speed distribution concentrated on the curve has zero
variance there. The first balance alone would only identify its
mean.

By the BV structure theorem \cite[Theorem~3.78]{AFP}, up to an
$\mathcal H^1$-null set, the jumps lie on countably many such
graphs except possibly where the tangent has zero time component.
The latter set projects to a time-null set by the area formula,
so it has zero jump mass by the marginal bound. On a graph,
$\mu_{i,0}$ can charge only the portion with
$|\gamma'-\lambda_i|\le\eta$, by the first relation in
\eqref{jumptangent} and $|c_i-\lambda_i|\le\eta$. The intervals
are disjoint. Since the jump density of $|Du|$ is positive, a
single family $i$ has positive density there at almost every jump.

\subsection{From a space-time estimate to a path}
The following additional information on the direction of the
path will be used in Section~\ref{entropyproof}.

\begin{lemma}\label{jumplemma}
At $\mathcal H^1$-almost every jump $(a,b,s)$ of $u$ there are
paths as in \eqref{admissible} with
\begin{equation}\label{jumpxone}
 \|U_j-u_*\|_\infty+\|U_j'\|_{X^4}\le C\delta,\qquad
                  \|\mathcal P_s(U_j)\|_{X^1}\longrightarrow0 .
\end{equation}
For the family $i$ with $|s-\lambda_i|\le\eta$, they satisfy
\begin{equation}\label{jumpcone}
 |(I-\pi_i)U_j'|\le c_1|r_i\trp U_j'|+E_j,\qquad
 E_j\ge0,\quad \|E_j\|_1\longrightarrow0 .
\end{equation}
One can prescribe $c_1>0$ by first taking $\eta$ and then the
data sufficiently small.
\end{lemma}

\begin{proof}
Fix a jump $(t_0,x_0)$ on a graph as above and put
$s=\gamma'(t_0)$. Use boxes
\[
 Q_r=\{|x-x_0|<r,\quad |t-t_0|<c_*r\},\qquad
                  c_*(1+|s|)<1/2 .
\]
For each family differentiate $\mu_0,\mu_1,\mu_2$ with respect to
length on the graph. The off-graph parts have density zero at
almost every graph point. At such a point, \eqref{jumptangent}
gives
\[
       (\mu_2-2s\mu_1+s^2\mu_0)(Q_r)=o(r).
\]
This follows also by bounding the nonnegative measure on the left
by its mass on a circumscribed ball. For the other families the
same estimate holds for $\mu_0$ itself. Choose radii decreasing to
zero with null boundary mass, then a diagonal subsequence
$\nu=o(r)$ realizing these estimates up to $o(r)$ and
$\iint_{Q_r}|u^\nu-u|=o(r^2)$. The mass of each $\rho$ on $Q_r$
is $O(r)$. Hence Cauchy--Schwarz and \eqref{jumpdiss} yield
\begin{equation}\label{jumpbox}
 \iint_{Q_r}\Big(\sum_{k\ne i}\rho_k+
      \rho_i|c_i-s|+\rho_i d_{L,i}+|Y|+|f|\Big)=o(r).
\end{equation}
Using \eqref{skgraph}, commute $P_i-s$ past $R_i(F)$ and
use $|(P_i-s)w_i|\le\rho_i(|c_i-s|+\eta d_{L,i})$. It follows that
\[
                      \iint_{Q_r}|m-sq|=o(r).
\]

The backward shift gives
$|w_{i0}|^2=\rho_i^2(1-\alpha_i^2-d_{L,i}^2)$.
On the set where $|\alpha_i|\le3/4$ and $d_{L,i}\le1/4$ one has
$\rho_i\le2|w_{i0}|$. On its complement the integral of $\rho_i$
is $O_\eta(\nu\delta)$ by \eqref{jumpdiss}. Thus $q$ is
$r_iw_{i0}$ up to an error bounded by
$(C\eta+C_\eta\delta)|w_{i0}|$ plus a function of integral $o(r)$,
by \eqref{jumpbox}. Projecting onto $r_i$ and its orthogonal
complement gives
\[
        |(I-\pi_i)q|\le c_1|r_i\trp q|+E,\qquad
                      E\ge0,\quad \iint_{Q_r}E=o(r).
\]
There is no sign restriction on $r_i\trp q$.

In the outer bands $r/2<|x-x_0|<r$ the tangent step equals $a$
on the left and $b$ on the right, by the choice of $c_*$. The
total $L^1$ error of $u^\nu$ there is $o(r^2)$ by the approximate
jump property. Averaging the two errors together, with the state
error divided by $r$, gives a time slice with
\[
 \int_{|x-x_0|<r}(|m-sq|+E)\dd x=o(1)
\]
and state error $o(r)$ on the bands.

On this slice set $y=(x-x_0)/\nu$. In each band the number of
whole unit cells is comparable to $r/\nu$. The mean cell $L^1$
error from the corresponding constant tends to zero. The sum of
the cell $H^4$ norms of the slope in $y$ is bounded by $C\delta$
by \eqref{regbound}, since translating the unit grid costs at
most a factor two. Pick a cell on each side on which both errors
tend to zero. The state then tends to the corresponding constant
in $H^5$ on that cell, by the bound on its mean and its derivative.
Cut off smoothly to the constant on each of the two cells, keeping
the intervening slice unchanged. This costs $o(1)$ in the $X^4$
norm of the slope and in the $L^1$ norm of the residual. On the
unchanged part $\mathcal P_s(U_j)=\nu(m-sq)$, so the slice
estimate gives \eqref{jumpcone} and
$\|\mathcal P_s(U_j)\|_1\to0$.

Finally $g=\mathcal P_s(U_j)$ is bounded in $X^3$ by the slope
bound and smoothness of the coefficients. On each unit interval
compactness gives
$\|g\|_{H^1}\le\epsilon\|g\|_{H^3}+C_\epsilon\|g\|_1$.
Summing, then taking the upper limit in $j$ and letting
$\epsilon\downarrow0$, proves \eqref{jumpxone}. Since the
uncut slope bound is $C\delta$ and the added cost is $o(1)$,
take $C\delta<d/2$ and discard finitely many paths.
\end{proof}

\section{Uniqueness of the vanishing viscosity limit}\label{limitproof}

The jump test \eqref{admissible} can be used in both directions.
Lemma~\ref{jumplemma} extracts layers from a convergent sequence.
Conversely, it is possible to insert any one of these layers into the equation
at \emph{every} viscosity. By \eqref{forced} the error at time $t$
is bounded by $Ct$ times the size of the profile residual. Thus a
jump seen along one sequence must propagate with the same speed
along all the others.

Combine this observation with the local comparison argument
of Bianchini and Bressan \cite[\S15, Lemma 15.2 and Remark 15.3]{BB}.
First construct a flow along a subsequence and determine its
action on steps and on intervals of small variation. Then
show that \eqref{admissible} and \eqref{diffuse} determine this
action to first order in time for any competing trajectory.

\subsection{Localization of the stability estimate}
For an interval $I=[a,b]$ write $I^r=[a-r,b+r]$. Let $U,V$ be
smooth prepared data of size at most $\delta$. For a fixed
sufficiently large $\Lambda$ the claim is
\begin{equation}\label{precone}
 \int_I |S_t^\nu U-S_t^\nu V|\dd x
 \le C\int_{I^{\Lambda t}} |U-V|\dd x
       +C\delta\big(\nu+\sqrt{\nu |I|}\big).
\end{equation}
The two data may have different limits at infinity. The bound
following \eqref{trial} permits the use of the same reference
state $u_*$ for both.

Take a smooth cutoff equal to one on $I^{\Lambda t}$, decreasing
to zero across an interval of length $\nu$ on either side.
Use it to interpolate between $U$ on the inside and $V$ on the
outside, obtaining $U^\sharp$. In viscosity units the derivatives
of the cutoff through order five are bounded on two unit intervals.
The product rule and $\|U-V\|_\infty\le 2\delta$ give preparation
of size $C\delta$. By \eqref{preparedflow} and \eqref{cellcomparison},
\[
 \|S_t^\nu U^\sharp-S_t^\nu V\|_1
 \le C\int_{I^{\Lambda t}}|U-V|\dd x+C\nu\delta .
\]

To compare $U$ with $U^\sharp$, write $u,v$ for their solutions
in viscosity units $(\tau,y)$ and $b_1=u-v$. Smooth the weight
$\exp(-\operatorname{dist}(y,I/\nu))$ by convolution with a
nonnegative mollifier of unit radius. The resulting $\omega$ is
comparable to that weight, with $|\omega'|+|\omega''|\le C\omega$.
Set
\[
 E(\tau)=\int\omega b_1\trp S(u)b_1\dd y .
\]
In fact, $E'\le C E$. Indeed, take the principal coefficients at
$u$. Symmetry of $SA$ allows integration by parts in the transport
term, and \eqref{regbound} bounds the differentiated coefficients.
For $\theta=0$ the principal diffusion term in $E'/2$ is, with
$M=S(u)B(u)$,
\[
 -\int\omega b_{1,y}\trp M b_{1,y}\dd y
   +\frac12\int b_1\trp(\omega M)_{yy} b_1\dd y .
\]
The remaining term involves $(B(u)-B(v))v_{yy}=O(|b_1|)$.
For $\theta=1$ the diffusion flux is
$B(u)b_{1,y}+(B(u)-B(v))v_y$. Its second term lies in
$\ran B(u)$ by the fixed range assumption. After one integration
by parts the derivative of $b_1$ paired with this term can be
replaced by $\Pd(u)b_{1,y}$, by \eqref{proj}. Thus the mixed
terms, including those from $(\omega S)_y$, cost at most
half the dissipation plus $CE$.

Since $E(0)\le C\delta^2 e^{-\Lambda t/\nu}$, choosing $\Lambda$
above the growth constant gives $E(t/\nu)\le C\delta^2$.
Cauchy--Schwarz on $I/\nu$ gives the last term of \eqref{precone}.
Increase $\Lambda$ also to exceed the absolute values of all
characteristic speeds in the chosen neighborhood.

\subsection{A flow along a subsequence}
Write
\[
 \cD_\rho=\{U:\|U-u_*\|_\infty+\TV(U)\le\rho\}.
\]
Fix the threshold $d$ in \eqref{admissible} sufficiently small
for the preceding estimates. Allow fixed multiples of $d$ in
preparing data, forming cutoffs, applying \eqref{forced} and
restarting a smooth solution. These operations require only
finitely many fixed enlargements. A further restriction on the initial
data appears below.

Given any sequence $\nu\downarrow0$, take a countable dense subset
of $\cD_d$ in $L^1_{\rm loc}$. Mollify its elements at scale $\nu$
with a fixed smooth kernel of compact support. These are prepared
data of size $Cd$. Indeed their derivatives in viscosity units of
orders one through six have $L^1$ norm at most $Cd$, by convolution
with the derivative measure of the datum. Use \eqref{cellbounds} as in
Section~\ref{approxdata}. By compactness and diagonal
extraction, convergence holds along one subsequence for every
element of the dense set, locally in space and uniformly on bounded
time intervals.

In \eqref{precone} one may use the same interval $I^{\Lambda T}$
for all $0\le t\le T$. Consequently the convergence extends to
all $U\in\cD_d$ and to all prepared data converging locally in
$L^1$ to $U$ with uniformly small preparation. Write $S_tU$ for
the result. Passing to the limit gives \eqref{cone}.

Comparison with the actual solution slice at time $t$, which
remains prepared by \eqref{regbound}, gives
\[
 S_{t+h}U=S_h(S_tU)\qquad\text{if }U,S_tU\in\cD_d .
\]
Translations commute with $S_t$, since translated data are
allowed in the same extraction. A shift of the unit grid changes
the $X^k$ norms by at most a factor two. Also, for some uniform
$C_*\ge1$ and every $\rho\le d$,
\[
 S_t\cD_\rho\subset\cD_{C_*\rho},\qquad
 \|S_tU-S_sU\|_1\le C_*\rho|t-s|
 \quad(U\in\cD_\rho).
\]
These bounds follow from the TV estimate and \eqref{timemod}
applied to the mollifications. In what follows, take $r_0>0$
so small that $C_*^2r_0<d$ and that Lemma~\ref{jumplemma} gives
\eqref{admissible} with threshold $d$ for all data in $\cD_{r_0}$.

\subsection{A step and a frozen linear flow}
Let $H_{a,b}$ have values $a,b$ to the left and right of zero.
If $(a,b,s)$ satisfies \eqref{admissible}, then
\begin{equation}\label{singlejump}
                  S_tH_{a,b}=H_{a,b}(\cdot-st).
\end{equation}
Indeed $H_{a,b}\in\cD_d$ since $|b-a|\le\|U_j'\|_{X^4}$
for each of the layers in that condition. Denote the profile
residual by $r_j$. Its $X^3$ norm is bounded for fixed $s$.
Hence $\|r_j\|_{X^1}\to0$ by the interpolation at the end of
the proof of Lemma~\ref{jumplemma}.
For fixed $j$, the curve $U_j((x-st)/\nu)$ has residual
$\nu^{-1}r_j((x-st)/\nu)$ of $X_\nu^1$ norm at most
$2\|r_j\|_{X^1}$. Its initial distance from $H_{a,b}$ is
$\nu\|U_j-H_{a,b}\|_1$, which tends to zero. Apply \eqref{forced}
and pass along the chosen subsequence, first on bounded intervals
and then on the line. This gives
\[
 \|S_tH_{a,b}-H_{a,b}(\cdot-st)\|_1\le Ct\|r_j\|_{X^1}.
\]
Now let $j\to\infty$. This order of limits permits arbitrarily
wide layers.

For the second comparison take $U\in\cD_d$, $I=(a,b)$ and
$V=\TV(U;I)$. Fix a trace value $\bar U$ inside $I$. Extend
$U|_I$ by its interior traces at the two ends and solve
$W_t+A(\bar U)W_x=0$ with this extended datum. Then, on the
shrinking interval $I_t=(a+\Lambda t,b-\Lambda t)$,
\begin{equation}\label{frozenflow}
               \int_{I_t}|S_tU-W(t)|\dd x\le CtV^2 .
\end{equation}
By \eqref{cone} the extension leaves $S_tU$ unchanged on $I_t$.
Mollify the extension on scale $\ell=\sqrt\nu$ and denote the
corresponding linear solution by $W^\ell$. Translation of the
constant spectral projections gives $\|W^\ell-\bar U\|_\infty
\le CV$ and, for $j\ge1$,
\[
 \|\partial_x^j W^\ell\|_1\le C_j V\ell^{1-j},\qquad
 \|\partial_x^j W^\ell\|_\infty\le C_j V\ell^{-j}.
\]
Hence the curve is prepared
uniformly for $\nu\le1$. For $0\le j\le2$,
\[
 \|\partial_x^j\mathcal E^\nu W^\ell\|_1
        \le C\ell^{-j}(V^2+\nu V/\ell).
\]
The transport error contains $A(W^\ell)-A(\bar U)$ of size $CV$.
Every derivative of this coefficient of order $k=1,2$ is bounded
by $CV\ell^{-k}$. In the diffusion terms put one derivative of
the state in $L^1$ and the remaining factors in $L^\infty$.
The unit interval embedding gives
$\|g\|_{X_\nu^1}\le C\sum_{j=0}^2\nu^j\|\partial_x^jg\|_1$.
Thus \eqref{forced} followed by $\nu\downarrow0$ proves
\eqref{frozenflow}.

Apply \eqref{frozenflow} to $H_{a,b}$ on an interval about zero,
with frozen state $a$. By \eqref{singlejump} the two time
derivatives at zero, tested near the origin, are
$-s(b-a)\delta_0$ and $-A(a)(b-a)\delta_0$. It follows that
\begin{equation}\label{jumpquadratic}
            |(A(a)-sI)(b-a)|\le C|b-a|^2 .
\end{equation}
In particular all nontrivial admissible jumps have uniformly
bounded speed.

\subsection{The equation on the diffuse derivative}
Let $v(t)=S_tU$ for $U\in\cD_{r_0}$. The time Lipschitz bound gives
$D_tv=\dd t\,m_t$ with $m_t$ a bounded family of spatial measures.
Indeed, at almost every $\tau$ the forward time quotients converge
weakly as measures to $m_\tau$. Differentiate the pairings of
$v(t)-v(0)$ with a countable dense set in $C_0(\R)$ and use the uniform $L^1$ bound on
the quotients. Also $D_xv=\dd t\,D_xv(t)$ by slicing.

At such a time $\tau$, take a bounded open interval $I$ and put
$V=\TV(v(\tau);I)$. Apply \eqref{frozenflow} to $v(\tau)$ and
test against smooth functions compactly supported in $I$. Divide
by $t$ and let $t\downarrow0$. The composition law and the initial
derivative of the linear flow give
\[
        |m_\tau+A(\bar U)D_xv(\tau)|(I)\le CV^2 .
\]
Replacing $\bar U$ by the precise representative of $v(\tau)$
preserves this estimate since the oscillation is at most $V$.
Thus the defect is absolutely continuous with respect to
$|D_xv(\tau)|$, and differentiation of measures gives density
zero away from its atoms, up to a set of $|D_xv(\tau)|$ measure
zero. By the BV slicing and structure theorems
\cite[Chapter 3]{AFP}, these atoms are the jumps on almost every
slice and the precise representatives agree for the diffuse
derivative. This proves \eqref{diffuse}, including the Cantor part.

\subsection{Comparison with an arbitrary trajectory}
Let $v$ now be any trajectory satisfying \eqref{diffuse} and the
jump condition \eqref{admissible}, Lipschitz in time in the $L^1$
difference, with $v(t)\in\cD_{C_*r_0}$. The claim is that at almost every
$\tau$, on every compact interval $K$,
\begin{equation}\label{localtangent}
          \|v(\tau+h)-S_hv(\tau)\|_{L^1(K)}=o(h)
                         \qquad(h\downarrow0).
\end{equation}
Both functions are defined even for data with unequal endstates.

First consider a single point $(\tau,\xi)$. For almost every $\tau$
and \emph{every} $\xi$, the planar approximate limit is either a
constant or a traveling step of speed $s$ satisfying
\eqref{admissible}. Indeed $v$ is locally BV in space and time.
The $\mathcal H^1$-null exceptional sets for the BV structure theorem
and the jump condition have null time projection. The same holds for
horizontal tangents to the jump set by the area formula. Write $H$
for the corresponding constant or step at time zero. For any fixed
$L>0$ the functions
\[
 \alpha\longmapsto
 \int_{-L}^L|v(\tau+h\alpha,\xi+hz)-H(z-s\alpha)|\dd z
\]
have integral tending to zero on $[0,1]$ by planar approximation.
They are equi-Lipschitz by the time bound and translation of $H$.
They therefore tend to zero at both endpoints. In particular the
states of $H$ are the two spatial traces at $\xi$. With $L=2\Lambda$,
\eqref{cone} at time $h$ and \eqref{singlejump} give
\begin{equation}\label{pointcone}
 \int_{\xi-\Lambda h}^{\xi+\Lambda h}
          |v(\tau+h)-S_hv(\tau)|\dd x=o(h).
\end{equation}

Next choose the intervals between these points, following
Bressan and De Lellis \cite[\S2, (2.10)--(2.11), (2.22)--(2.25)]{BDL}.
Up to an $\mathcal H^1$-null set, cover the jumps by countably
many Lipschitz graphs $x=\psi_j(t)$ with uniformly bounded slopes.
Indeed, use countable $C^1$ rectifiability, restrict the curves
near points with tangent speed bounded as in \eqref{jumpquadratic},
and extend the resulting graphs with the same bound. Include all
rational constant graphs and choose $\Lambda$ larger than their
common Lipschitz bound. Require $\tau$ also to be a Lebesgue point
of the variation and its square on the open interval between
each pair of graphs, taking zero for an empty interval. These
functions are bounded and measurable by lower semicontinuity of
variation on open intervals. The additional exclusions are null.

Enclose $K$ in an interval with rational endpoints. For any
$\zeta>0$ subdivide it at finitely many of the $\psi_j(\tau)$ so
that each open subinterval has variation at most $\zeta$. To see this,
select all atoms larger than $\zeta/4$, which lie on the graphs
by the trace statement above. For the remaining measure every
sufficiently short interval has mass at most $\zeta/2$, since
otherwise compactness would give a larger atom. Add a fine
rational mesh.

Fix one such interval $I=(a,b)$ and set
$I_\ell=(a+\Lambda\ell,b-\Lambda\ell)$ and
$V_\ell=\TV(v(\tau+\ell);I_\ell)$. Freeze $A_0=A(\bar U)$ at an
interior trace of $v(\tau)$ on $I$, and use $W$ from the comparison
\eqref{frozenflow}. For almost every $\ell>0$ with $I_\ell$ nonempty,
the spatial source measure at time $\tau+\ell$ in
$D_tv+A_0D_xv$ has mass on $I_\ell$ at most
\begin{equation}\label{gapsource}
 C\left(V_\ell+V_0+
       \frac{\|v(\tau+\ell)-v(\tau)\|_1}{|I_\ell|}\right)V_\ell .
\end{equation}
Indeed the parentheses bound the distance from either trace to
$\bar U$ by comparison with the spatial means on $I_\ell$ at
the two times. On the diffuse part use \eqref{diffuse}. At a
jump from $p$ to $q$ of speed $s$ the contribution per unit time
is $(A_0-sI)(q-p)$ by the BV jump formula. Use \eqref{jumpquadratic}
at $p$ and sum the squares of the jump sizes, bounded by $V_\ell^2$.

Project the equation onto the eigenspaces of $A_0$ and translate
each scalar test backwards along its characteristic. A test supported
in $I_h$ stays inside $I_\ell$ at all intermediate times. Thus the
$L^1(I_h)$ distance of $v(\tau+h)$ from $W(h)$ is bounded by a
constant times the integral of \eqref{gapsource} over $0<\ell<h$.
The interval between the two chosen graphs contains $I_\ell$ and
equals $I$ at $\ell=0$. By the Lebesgue point property the upper
averages of $V_\ell$ and $V_\ell^2$ are bounded by $V_0$ and $V_0^2$,
respectively. The quotient in \eqref{gapsource} tends to zero for
this fixed interval. This yields
\[
 \limsup_{h\downarrow0}\frac1h
       \int_{I_h}|v(\tau+h)-W(h)|\dd x\le CV_0^2 .
\]
Combine this with \eqref{frozenflow} and use \eqref{pointcone} at
the finitely many endpoints. The sum of the squared variations
is at most $\zeta\TV(v(\tau))$. Letting $\zeta\downarrow0$ proves
\eqref{localtangent}.

Finally, fix $T>0$. By composition and \eqref{cone}, for $0<h<T-\tau$,
\[
 \|S_{T-\tau-h}v(\tau+h)-S_{T-\tau}v(\tau)\|_{L^1(K)}
 \le C\|v(\tau+h)-S_hv(\tau)\|_{L^1(K^{\Lambda T})}.
\]
The right side is $O(h)$ for all $\tau$ and $o(h)$ almost
everywhere. Hence the distance of $S_{T-\tau}v(\tau)$ from its
initial value in $L^1(K)$ is Lipschitz with zero derivative almost
everywhere. It vanishes identically, proving $v(T)=S_Tv(0)$.

In particular, take for $v$ the trajectory of any other subsequential
flow with initial datum in $\cD_{r_0}$. Its jumps satisfy
\eqref{admissible} by Lemma~\ref{jumplemma}, and the preceding argument establishes
\eqref{diffuse} for every such flow. Thus all subsequences give the
same limit. Choose $C_*$ from the outset to dominate the constant
in \eqref{cone} and put $r=r_0/C_*$.
An invariant domain $\cD$ is the
$L^1_{\rm loc}$ closure of $\bigcup_{t\ge0}S_t\cD_r$, contained in
$\cD_{r_0}$ by the uniform bounds. Invariance follows from
composition and \eqref{cone}.
This proves Corollary~\ref{limit} and the characterization
\eqref{diffuse}, \eqref{admissible}.

\subsection{Dependence on the viscosity matrix}\label{differentlimits}
The dependence anticipated in \cite[Remark 15.4]{BB} occurs even
for two positive divergence viscosities commuting with $A$. Take
states $(u,v)$ near zero and, for $k=1,2$, put
\[
 A=\begin{pmatrix}u&0\\-2u&2+u\end{pmatrix},\qquad
 B_k=\begin{pmatrix}1&0\\(1-k)u&k\end{pmatrix}.
\]
Both matrices have eigenvectors $(1,u)\trp,(0,1)\trp$.
With these columns in $R$ the symmetrizer $(R^{-1})\trp R^{-1}$
satisfies (H1), and (H2)--(H3) hold. The second row of $A$ is
not a gradient. Writing $z=v-u^2/2$ in the smooth equations gives
\[
 u_t+u u_x=\nu u_{xx},\qquad
 z_t+(2+u)z_x=\nu(k z_{xx}+u_x^2).
\]
Take the same left and right states $(u,z)=(a,0),(0,0)$ with
$a>0$ small. The Burgers wave has speed $s=a/2$ and profile
$U(y)=a/(1+e^{ay/2})$. Along it the second equation becomes
\[
 k Z''-(2+U-s)Z'=-U'^2,\qquad Z(-\infty)=0 .
\]
The integrable solution for the slope is
\[
 Z'(y)=\frac1k\int_y^\infty
 \exp\left(-\frac1k\int_y^\xi(2+U(\zeta)-s)\dd\zeta\right)
 U'(\xi)^2\dd\xi .
\]
Integrate in $y$, interchange the integrals and put $y=\xi-kr$.
The right trace is
\[
 J_k=\int_\R U'(\xi)^2\int_0^\infty
        \exp\left(-\int_0^r(2+U(\xi-kp)-s)\dd p\right)\dd r\dd\xi .
\]
Since $U$ decreases strictly, $0<J_2<J_1$. Both are $O(a^3)$
since $2+U-s>1$ and $\int_\R U'^2\dd y=a^3/12$.

To finish, verify \eqref{admissible} in the original coordinates.
The profile $(U,Z+U^2/2)$ has slope of $X^4$ norm $O(a)$.
Indeed $\|U^{(j)}\|_1=O(a^j)$ for $j\ge1$, and the equation for
$Z'$ starting with $\|Z'\|_1=J_k$ bounds the $L^1$ norms of its
first five derivatives by $Ca^3$. Use the unit interval embedding
and the product rule. Cut off the profile to its endstates on
two unit intervals tending to infinity on opposite sides. The
tail norms of the slope and the deviations from the endstates
tend to zero, so the change in the slope norm and the $L^1$
residual tend to zero.

For the second jump, at speed $2$, take the layer
$(0,J_k(1-\chi(y/L)))$, where $\chi$ is a fixed smooth step
from zero to one on $[0,1]$. Its slope norm is $O(J_k)$ for
$L\ge1$ and its residual norm is $kJ_k\|\chi''\|_1/L$. Thus both
jumps satisfy the test for small $a$. The piecewise constant
trajectory with intermediate state
\[
                 (u,z)=(0,J_k)\qquad(st<x<2t)
\]
and the prescribed outer states has the required initial trace,
is Lipschitz in time in the $L^1$ difference and has zero diffuse
derivative. By the characterization following Corollary~\ref{limit} it is the selected
solution. The two viscosity matrices therefore give distinct
limits for the same Riemann data.

\section{Entropy selection for conservation laws}\label{entropyproof}

Suppose $A=Df$ and the diffusion is $\nu\partial_x(B(u)u_x)$.
The viscous flux tends to zero in $L^1((0,T)\times\R)$, with norm
at most $C\nu T\delta$. Hence the limit is a weak solution with
the given trace. The paths of Lemma~\ref{jumplemma} serve to
decide which direction of traversal of the Hugoniot curve is
admissible. The key point is that the error in \eqref{jumpcone}
is integrable even when the path spends arbitrarily long near an
intermediate state.

\subsection{The Liu inequality}
At a jump covered by that lemma write
\[
        F_\sigma(U)=f(U)-f(a)-\sigma(U-a).
\]
Since $\mathcal P_s(U_j)=(F_s(U_j)-B(U_j)U'_j)'$, integration
from the constant left end gives
\begin{equation}\label{hugflux}
 F_s(U_j)=B(U_j)U'_j+o(1)\qquad\text{uniformly in }y .
\end{equation}
At the right end this gives the Rankine--Hugoniot relation
$F_s(b)=0$. The error in \eqref{hugflux} may be large relative to
the slope where the latter is small.

Let $r$ be either choice of sign of $r_i$, and set $\Pi=I-rr\trp$.
For $\sigma$ in a small fixed interval about $\lambda_i$ solve
\[
 \Pi F_\sigma(a+zr+Y)=0,\qquad Y=Y(z,\sigma)\in r^\perp ,
\]
and put $g(z,\sigma)=r\trp F_\sigma(a+zr+Y(z,\sigma))$.
The derivative in $Y$ is a small perturbation of
$(A_*-\sigma I)|_{r^\perp}$, uniformly invertible by
the spectral gap. The implicit function theorem gives a unique small solution
with $Y(0,\sigma)=0$. Consequently $r\trp(b-a)\ne0$, and the sign is fixed so that
$z_b=r\trp(b-a)>0$.

For $|z|\le C\delta$ the transverse residual at $Y=0$ is
$O(\delta|z|)$, so $|Y|\le C\delta |z|$. Differentiation in
$\sigma$ gives the same bound on $Y_\sigma$, since the right hand
side of the differentiated transverse equation is $Y$. The
quotient $g/z$ extends smoothly at zero and satisfies
\begin{equation}\label{hugspeed}
 \frac{g(z,\sigma)}{z}=\lambda_i-\sigma+O(\delta),\qquad
 \partial_\sigma\frac{g(z,\sigma)}{z}=-1+O(\delta^2).
\end{equation}
Indeed $r\trp(Df-\sigma I)\Pi=O(\delta)$. The unique root of this
quotient defines the local Hugoniot speed $\sigma_i(z)$, and
$\sigma_i(z_b)=s$.

Now set $z=z(y)=r\trp(U_j(y)-a)$. By \eqref{hugflux} and uniform
transverse invertibility,
\[
           |\Pi(U_j-a)-Y(z,s)|\le C|U'_j|+o(1).
\]
The cost of replacing $U_j$ by its point on the graph in
$r\trp F_s$ is therefore at most $C\delta|U'_j|+o(1)$. Write
$U_j'=rz'+\Pi U'_j$ in the right hand side of \eqref{hugflux}.
Since $\beta_i=r\trp B_*r>0$, \eqref{jumpcone} yields
\begin{equation}\label{hugorientation}
          |g(z,s)-\beta_i z'|
       \le (Cc_1+C_\eta\delta)|z'|+CE_j+o(1).
\end{equation}
First require $Cc_1<\min_i\beta_i/4$. Choose $\eta$ for
\eqref{jumpcone} and then take the data small enough that
$C_\eta\delta<\min_i\beta_i/4$.

Suppose $g(z,s)\le-\kappa<0$ throughout a closed interval
$[p,q]\subset(0,z_b)$ of positive length. For large $j$ the
uniform error in \eqref{hugorientation} is less than $\kappa/2$,
so $(z')_+\le CE_j$ whenever $p\le z\le q$. Yet $z$ starts at
zero and ends at $z_b$. Integrating the derivative of
$\min(q,\max(p,z))$ gives
\[
       q-p\le \int_{\{p<z<q\}}(z')_+\dd y
             \le C\|E_j\|_1\longrightarrow0 .
\]
Thus $g(z,s)\ge0$ on $[0,z_b]$. By \eqref{hugspeed}, followed by
continuity at zero,
\[
                 \sigma_i(z_b)=s\le\sigma_i(z)
                       \qquad(0\le z\le z_b).
\]
This is Liu's condition. The sign argument used positivity of
$B_*$ only in the characteristic direction $r$.

\subsection{Identification of the semigroup}
The uniqueness theorem applies to a globally
strictly hyperbolic flux. In the translated variable $w=u-u_*$,
extend the local flux as
\[
 A_*w+\chi(w/\rho)\big(f(u_*+w)-f(u_*)-A_*w\big)
\]
with a smooth cutoff equal to one on the unit ball and zero
outside the ball of radius two. Its derivative is $A_*+O(\rho)$
uniformly. Fix $\rho$ small and keep all states and the relevant
portions of the Hugoniot curves inside the ball of radius $\rho$.

Keep a working radius $R$ for Corollary~\ref{limit} and take the
final radius $r_0$ small enough that $3r_0<R$ and that
$3C_*r_0$ lies below the small variation threshold for the
standard semigroup. Here $C_*$ can be increased to cover the
variation estimate. This leaves room to modify the far fields.

For data equal to $u_*$ outside a compact interval,
\eqref{timemod} puts the limit in $u_*+L^1$ at every time. After
translation by $u_*$, the uniform variation bound places the
trajectory in the small BV domain of the standard semigroup.
The uniqueness theorem of Bressan and De Lellis
\cite[Theorem~1.1]{BDL} identifies the trajectory with the
identity-viscosity limit of Bianchini and Bressan
\cite[Theorem~1]{BB}. The exceptional jumps of
Lemma~\ref{jumplemma} cause no difficulty here. Their projection
onto the time axis is null and can be added to the exceptional
set of times in the first step of \cite[\S2]{BDL}.

For arbitrary endstates set the initial function equal to $u_*$
outside an expanding interval. This adds at most
$2\|u_0-u_*\|_\infty$ to the variation, so the modified datum
belongs to $\cD_{3r_0}\subset\cD_R$. By \eqref{cone} at radius $R$ and
\cite[(13.13)]{BB}, both semigroups agree locally with their
respective truncations on every fixed bounded space-time rectangle
once the interval is large enough. This identifies the limit for
all the data under consideration.

For each smooth convex entropy pair $(\eta_e,Q_e)$ the
identity-viscosity solutions $v^\nu$ satisfy
\[
 \partial_t\eta_e(v^\nu)+\partial_x Q_e(v^\nu)
 =\nu\partial_{xx}\eta_e(v^\nu)
   -\nu(v^\nu_x)\trp D^2\eta_e(v^\nu)v^\nu_x .
\]
The last term is nonpositive, and the first on the right tends to
zero in distributions. Passing to the limit proves the entropy
inequalities and completes the identification of the limit.
For the original viscosity a direct argument would require a sign
for the symmetric part of $D^2\eta_e B$. The hypotheses impose no
such condition on every convex entropy.

\subsection{A scalar example with nondivergence diffusion}
The extra term $-\nu DB(u)[u_x]u_x$ obtained on writing
$\nu B(u)u_{xx}$ as a divergence plus a remainder can change even
a scalar shock speed. Consider
\[
          u_t+(u^2/2)_x=\nu(1+u)u_{xx}
\]
with small Riemann data $a>0$ on the left and $0$ on the right.
The change of state $v=\log(1+u)$ gives
\[
           v_t+(e^v-1-v)_x=\nu(e^v)_{xx}.
\]
The transformed problem has positive divergence viscosity and
strictly convex flux. Use smooth mollifications at width $\nu$
of the initial step. The transformed data remain prepared by the
chain rule in the variable $y=x/\nu$, since the logarithm has
bounded derivatives near $1$. Thus the conservative identification
just proved gives the entropy shock with speed
\[
 s=\frac{a}{\log(1+a)}-1
   =\frac{\int_0^a u(1+u)^{-1}\dd u}{\int_0^a (1+u)^{-1}\dd u}
   <\frac a2 .
\]
The inequality follows from the strictly decreasing weight.
Returning to $u$ preserves the speed, which differs from the
Rankine--Hugoniot speed $a/2$ of the original flux.

\end{document}